\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=0.87in]{geometry}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},pdftitle={Freeness and first relations for deformed Newton sums}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{corollary}{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\Sym}{\mathfrak S}
\title{Freeness and first relations for deformed Newton sums}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{First published December 2, 2026; revised December 3, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24744384}\\
\small \href{https://github.com/6/clank-lab/tree/deformed-newton-sums-v3/results/deformed-newton-sums/checks}{Exact checks}}
\begin{document}
\maketitle
\begin{abstract}
For two lists of $r,s\ge1$ variables and nonzero complex $q,t$ that are not roots of unity, Sergeev and Veselov's deformed Newton sums are $P_j=a_j\sum_{i=1}^r x_i^j+\sum_{i=1}^s y_i^j$ with $a_j=\frac{q^j-1}{1-t^j}$. Sergeev and Veselov described the relations and the algebra of these sums when $q^it^j\ne1$ for all $i,j>0$. We show that the algebra has the generic Hilbert series, counting partitions $\lambda$ with $\lambda_{r+1}\le s$, if and only if $q^it^j\ne1$ for $1\le i\le r$, $1\le j\le s$. It is then free over $\mathbb C[P_1,\ldots,P_{r+s}]$ exactly when also $q^i\ne t^j$ in this range, confirming an expectation of Etingof and Rains, who proved this for generic parameters. If instead $q^it^j=1$ in this range, every positive solution is a multiple of the least one, $(m,n)$. Giving $P_j$ weight $j$, there is exactly one relation of least weight up to scale, of weight $nr+ms+1-(m-1)(n-1)$. The algebra is Cohen--Macaulay exactly when $(m,n)$ is $(1,1)$, $(1,2)$ or $(2,1)$.

Now let $m\ge2$ and $t=q^{-m}$, so that the $P_j/a_j$ are the power sums of $r$ single entries and $s$ geometric strings of length $m$. We prove that as $q\to1$ the ideal of the strings specializes to that of $s$ blocks of $m$ equal entries, a degeneration stated by Etingof and Stoica and by Feigin and Silantyev. At every $q$ of infinite order the algebra has the Hilbert series of the symmetric functions on the blocks, and the coordinate ring of the strings is Cohen--Macaulay exactly when $m=2$ or $r<m$, as Etingof, Gorsky and Losev proved for blocks, with depth independent of $q$. Hence on $q^2t=1$ and $qt^2=1$ the algebra is free in all ranks. Earlier bases of Feigin, Jimbo, Miwa and Mukhin and of Kasatani, Miwa, Sergeev and Veselov gave special cases at generic $q$.

This work has not yet been reviewed by experts. The proofs, computations, code and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}

Let $X=(x_1,\ldots,x_r)$ and $Y=(y_1,\ldots,y_s)$ with $r,s\ge1$, and write $p_j(X)=\sum_i x_i^j$, with the same convention for $Y$. Give each variable degree one. For $q,t\in\mathbb C^\times$ of infinite order, take Sergeev and Veselov's deformed Newton sums~\cite[(12)]{SV} in Etingof and Rains's coordinates:
\[
 a_j=\frac{q^j-1}{1-t^j},\qquad P_j=a_jp_j(X)+p_j(Y),\qquad
 A=\C[P_1,P_2,\ldots],\qquad S=\C[P_1,\ldots,P_{r+s}].
\]
Put $\Lambda=\C[p_1,p_2,\ldots]$, with $p_j$ of weight (degree) $j$, and let $R=\C[X,Y]^{\Sym_r\times\Sym_s}$ be the ring of separately symmetric polynomials. Define the graded algebra map $\Phi:\Lambda\to R$ by
\[
    \Phi(p_j)=P_j/a_j=p_j(X)-g_jp_j(Y),\qquad g_j=(1-t^j)/(1-q^j).
\]
Its kernel is the ideal of relations among these normalized sums. Rescaling each generator by $a_j\ne0$ gives the corresponding relations among the $P_j$. Write $\Phi_k$ for the restriction to degree $k$. A first relation is a nonzero homogeneous relation of least degree.

The fat hook consists of the partitions $\lambda$ whose diagrams fit in the union of the first $r$ rows and the first $s$ columns. Its counting series is $h_{r,s}(u)=\sum_{\lambda_{r+1}\le s}u^{|\lambda|}$. A positive integer pair $(m,n)$ is \emph{bounded} if $m\le r$ and $n\le s$, and \emph{unbounded} otherwise. We call $q^m=t^n$ a direct equality and $q^mt^n=1$ an inverse equality. Two independent vectors in the lattice $\{(v,w)\in\mathbb Z^2:q^vt^w=1\}$ would force both parameters to be roots of unity by elimination. Thus if a positive solution exists, every positive solution is a multiple of its least pair $(m,n)$. These two integers need not be coprime: on $qt=-1$ the least pair is $(2,2)$.

\begin{theorem}\label{thm}
The algebra $A$ is finite free over $S$ with Hilbert series $h_{r,s}$ if and only if
$q^m\ne t^{\pm n}$ for every bounded pair. The Hilbert series alone equals $h_{r,s}$ if and only if no bounded pair satisfies $q^mt^n=1$.

If there is a bounded pair with $q^mt^n=1$, let $(m,n)$ be the least such pair. Then $\ker\Phi_k=0$ for $k<d$ and $\dim\ker\Phi_d=1$, where
\[
                  d=nr+ms+1-(m-1)(n-1).
\]
\end{theorem}

When the Hilbert series is $h_{r,s}$, the first relation has the degree of the smallest diagram outside the fat hook, the $(r+1)$-by-$(s+1)$ rectangle. At a bounded inverse equality the first degree is smaller by $(r+1)(s+1)-d=(r-m+1)(s-n+1)$. For example, at $r=s=1$ and $t=q^{-1}$ the normalized sums $\Phi(p_j)=x^j+(y/q)^j$ are ordinary power sums of two entries, so the third elementary symmetric function $e_3$, which vanishes on two entries, gives $\Phi(e_3)=0$, and the first relation has degree three instead of four. Etingof and Rains proved Cohen--Macaulayness with series $h_{r,s}$ outside a countable union of curves~\cite[Thm.~3.2(ii)]{ER}. For $r=s=1$ and $t\ne q^{\pm1}$ they proved freeness with series $h_{1,1}$~\cite[\S2.3, Thm.~2.4(i)]{ER}; Appendix~\ref{app:example} treats $t=q^{-1}$.

\begin{corollary}[confirming an expectation of Etingof and Rains~{\cite[Rem.~3.4(1)]{ER}}]
For any $c\ne0$, the algebra with coefficients $c^ja_j$ is Cohen--Macaulay with Hilbert series $h_{r,s}$ exactly when $q^m\ne t^{\pm n}$ for every bounded pair.
\end{corollary}
\begin{proof}
Replacing $X$ by $cX$ absorbs $c^j$. In the absence of a bounded direct equality, Lemma~\ref{lem:K} gives a polynomial ring $S$ over which $R$ is finite. Thus $S\subseteq A\subseteq R$ makes $P_1,\ldots,P_{r+s}$ homogeneous parameters for $A$. Cohen--Macaulayness is then equivalent to freeness over $S$ by Auslander--Buchsbaum. At a bounded direct equality, finite generation fails by Sergeev and Veselov's criterion~\cite[Thm.~5.1, Lem.~5.2]{SV}, transferred to $A$ by Etingof and Rains~\cite[Prop.~3.1, Thm.~3.2(i)]{ER}. At a bounded inverse equality Theorem~\ref{thm} gives a different Hilbert series.
\end{proof}

\begin{theorem}\label{thm:cm}
Suppose that $q^mt^n=1$, where $(m,n)$ is the least positive solution, $m\le r$ and $n\le s$. Let $K\supseteq A$ be Sergeev and Veselov's shifted-diagonal algebra of the $f\in R$ whose value at $(x_r,y_s)=(z,z)$ is unchanged when this pair is replaced by $(tz,qz)$ (Section~\ref{sec:shift}).
\begin{enumerate}
\item[(i)] If $(m,n)=(1,1)$, then $A=S$ is a polynomial ring.
\item[(ii)] If $(m,n)\notin\{(1,1),(1,2),(2,1)\}$, then the $A$-module $K/A$ is nonzero and supported in codimension at least two. Consequently $A$ does not satisfy Serre's condition $S_2$ and is not Cohen--Macaulay. The finite extension $K$ of $A$ satisfies $S_2$ and agrees with $A$ in codimension one, so it is the $S_2$-ification of $A$.
\item[(iii)] If $(m,n)=(1,2)$ and $r=1$, or $(m,n)=(2,1)$ and $s=1$, then $A$ is free over $S$ with basis $1,P_N,\ldots,P_N^{N-2}$, where $N=nr+ms$.
\end{enumerate}
\end{theorem}

With the corollary and Theorem~\ref{thm:wheelcm}(iii) below, this decides Cohen--Macaulayness at every parameter of infinite order: at a bounded inverse equality, $A$ is Cohen--Macaulay exactly when the least pair is $(1,1)$, $(1,2)$ or $(2,1)$.

\paragraph{Equal strings.} Now let $q^mt=1$ with $m\ge2$, so that $(m,1)$ is the least pair, and put $N=r+ms$. By Section~\ref{sec:reversal}, $A$ is generated by the power sums of the $N$ entries $x_k$ and $tq^iy_l$ ($0\le i<m$): $r$ single entries and $s$ geometric strings of ratio $q$ and length $m$. As $q\to1$ each string becomes $m$ equal entries. The corresponding algebra
\[
 A^{\rm rat}=\C[\,p_j(X)+m\,p_j(Y):j\ge1\,]\subseteq R
\]
is the ring of symmetric functions on the coincident root locus $X_m^s\subseteq\C^N$ of tuples with $s$ disjoint blocks of $m$ equal entries, a case of~\cite[Prop.~2.2]{BCES}.

\begin{theorem}\label{thm:strings}
Let $m\ge2$, let $q\in\C^\times$ have infinite order and let $t=q^{-m}$. Then $\Hilb A=\Hilb A^{\rm rat}$.
\end{theorem}

For $3\le m\le r$, $A$ is not Cohen--Macaulay by Theorem~\ref{thm:cm}(ii); for $r<m$, Theorem~\ref{thm} gives freeness. With Theorem~\ref{thm:wheelcm}(iii), $A$ is Cohen--Macaulay exactly when $m=2$ or $r<m$, as Brookner, Corwin, Etingof and Sam proved for $A^{\rm rat}$~\cite[Thm.~1.2(2)(a)]{BCES}. Let $Z_q\subseteq\C^N$ be the union of the subspaces on which $s$ disjoint index tuples $i_1<\cdots<i_m$ satisfy $x_{i_{a+1}}=qx_{i_a}$, let $J_q$ be its ideal and $B_q=\C[x_1,\ldots,x_N]/J_q$, so that $B_1=\C[X_m^s]$. The image in $B_q$ of the symmetric polynomials $\C[x_1,\ldots,x_N]^{\Sym_N}$ is $A$ (Section~\ref{sec:strings}).

\begin{theorem}\label{thm:wheelcm}
Let $m\ge2$, $s\ge1$ and $r\ge0$, and let $q\in\C^\times$ have infinite order.
\begin{enumerate}
\item[(i)] The set of $i$ with $H^i_{\mathfrak m}(B_q)\ne0$, where $\mathfrak m=(x_1,\ldots,x_N)$, does not depend on $q$. In particular neither does the depth of $B_q$.
\item[(ii)] $B_q$ is Cohen--Macaulay if and only if $m=2$ or $s=\lfloor N/m\rfloor$, that is, $r<m$.
\item[(iii)] If $m=2$ and $r\ge1$, then $A$ is free over $S$.
\end{enumerate}
\end{theorem}

Exchanging the lists gives the same statements on $qt^m=1$.

\paragraph{Prior work.}
Earlier bases give the first degree of Theorem~\ref{thm} and its uniqueness at the generic point of the curve for $s=n=1$, $r\ge m\ge2$, by Feigin, Jimbo, Miwa and Mukhin~\cite{FJMM}, and for $(s,m,n)=(2,2,1)$, $r\ge2$, by Kasatani, Miwa, Sergeev and Veselov~\cite{KMSV}. Separately, at the generic point of the curve $q=t^{-(D-1)}$ with $s=1$, $r\le D+1$ and $D\ge3$, Yangcheng Li's concurrent work identifies the image with a difference kernel, and for $r=D+1$ gives a free decomposition~\cite[Prop.~6.9, App.~B.2]{Li}; we infer the hook series $h_{r,1}$ there. Appendix~\ref{app:credit} gives details and related work, with rational analogues.

For equal strings, Etingof and Stoica write: ``The ideals of Theorem 5.14 are rational limits of the ideals defined in [FJMM], see also [Ka]''~\cite[Rem.~5.11]{ES}. Appendix~\ref{app:credit} discusses its numbering. Feigin and Silantyev write that ``the degenerations of the ideals $I_D$ at $\eta\to0$ give invariant parabolic ideals for the rational Cherednik algebra''~\cite[Rem.~3.3]{FS}, and identify their ideals in type $A$ with Kasatani's~\cite[Rem.~3.4]{FS}. Neither remark comes with a proof. Lemma~\ref{lem:limitideal} proves it for the ideals of $s$ strings. For $s=m=2$, Kasatani, Miwa, Sergeev and Veselov obtained the Jack basis of the rational ideal as limits of their Macdonald basis~\cite[Thms.~2.2, 5.2]{KMSV}. For $s=1$, Feigin, Jimbo, Miwa and Mukhin gave Macdonald and Jack bases with the same index set~\cite[Thm.~2.4]{FJMM}, \cite[Thm.~4.2]{FJMMjack}. These bases give Theorem~\ref{thm:strings} in those cases at a generic point of the curve. The proof uses Etingof and Stoica's Theorem~5.10 and Lemma~5.13. As they note, Dunkl conjectured and partially proved Theorem~5.10, and Enomoto proved it for $c\notin\frac12+\mathbb Z$~\cite[\S5.2]{ES}, \cite{En}. Etingof and Stoica's proof generates the ideals $I_c^j$ by the singular polynomials of Dunkl's classification~\cite[\S6]{Du05}, \cite[Lem.~5.12 and after Lem.~5.13]{ES}.

For $m\ge3$, Enomoto's composition factors of the Laurent polynomial representation~\cite[\S4.5, Cor.~6.4]{En} give the Laurent analogue of Lemma~\ref{lem:flat} (Appendix~\ref{app:credit}). Braverman, Etingof and Finkelberg proved that $q$-deformed quasi-invariants have the rational Hilbert series and are Cohen--Macaulay for all but countably many $q$~\cite[Thm.~6.2]{BEF}, using their cyclotomic double affine Hecke algebra, whose first level~\cite[\S3.5]{BEF} we use. Etingof, Gorsky and Losev proved Theorem~\ref{thm:wheelcm}(ii) for blocks~\cite[Props.~3.9, 3.11]{EGL}, and our proof of its failure follows theirs. Their positive case uses an action of the rational Cherednik algebra on local cohomology~\cite[Lem.~3.4, \S3.2]{EGL}, of which Lemma~\ref{lem:loccoh} is the level-one cyclotomic analogue.

\paragraph{Outline of the proof.}
An exact complex gives the series of $K$ and its freeness off bounded direct equalities (Lemma~\ref{lem:K}), and a minor of the Macdonald scalar product gives $A=K$ off bounded inverse equalities (Lemma~\ref{lem:hook}). On a bounded inverse curve, Macdonald eigenvalues bound the first degree and the number of relations in it (Lemma~\ref{lem:lower}), and a finite alphabet or polynomial reversal supplies one (Lemma~\ref{lem:upper}). For Theorem~\ref{thm:cm}(ii), $A=K$ in codimension one (Lemma~\ref{lem:codimone}).

For Theorem~\ref{thm:strings}, Kasatani's stability of the ideal of $s$ strings, the rational limit of Baker and Forrester's $q$-Dunkl operator and Etingof and Stoica's classification identify the limit ideal with that of $X_m^s$, and a Hecke symmetrizer passes to the symmetric parts. At a given $q$, the specialization of the generic ideal is $J_q$ (Lemma~\ref{lem:flat}). Near a nonzero point, rescaling makes the strings through it independent of $q$, and induction on $N$ applies. A discrepancy supported only at the origin vanishes, by a commutator identity between a $q$-Dunkl operator and the power sums (Lemma~\ref{lem:descent}). For Theorem~\ref{thm:wheelcm} (Section~\ref{sec:strings}), local cohomology carries such operators, because Braverman, Etingof and Finkelberg's algebra is flat over $\C[x]$. For $m=2$, $A$ is free as a graded direct summand of $B_q$, which is free over the first $r+s$ power sums.

\section{The shifted-diagonal conditions}\label{sec:shift}

Write $X'=(x_1,\ldots,x_{r-1})$ and $Y'=(y_1,\ldots,y_{s-1})$. Sergeev and Veselov's shifted-diagonal algebra~\cite[\S5]{SV} in Etingof and Rains's coordinates~\cite[Prop.~3.5]{ER} is
\[
 K=\ker(\Delta_z:R\to\C[X',Y',z]),\qquad
 \Delta_z f=f(X',z;Y',z)-f(X',tz;Y',qz).
\]
The identity $a_j(t^j-1)+(q^j-1)=0$ gives $\Delta_zP_j=0$, hence $A\subseteq K$.

\begin{lemma}\label{lem:K}
For all nonzero $q,t$ of infinite order, $\Hilb K=h_{r,s}$. If $q^m\ne t^n$ for $1\le m\le r$, $1\le n\le s$, then $S$ is polynomial and $K$ is a finite free graded $S$-module.
\end{lemma}
\begin{proof}
For $0\le k\le b=\min(r,s)$ retain the first $r-k,s-k$ variables of the two lists, denoted $X^{(k)},Y^{(k)}$. Use $k$ additional variables for pairs that have already been evaluated. Put
\[
 C^k=\C[X^{(k)}]^{\Sym_{r-k}}\otimes
       \C[Y^{(k)}]^{\Sym_{s-k}}\otimes
       (z_1\cdots z_k)\C[z_1,\ldots,z_k]^{\rm alt},
\]
where the last superscript means alternating polynomials. For $f\in C^k$ set
\[
 (\delta f)(X^{(k+1)},Y^{(k+1)};z_1,\ldots,z_{k+1})=
 \sum_{i=1}^{k+1}(-1)^{i-1}\Delta_{z_i}f(\cdot;z_1,\ldots,\widehat z_i,\ldots,z_{k+1}).
\]
Here $\Delta_{z_i}$ inserts $(z_i,z_i)$ and $(tz_i,qz_i)$ into the last available pair of slots and subtracts. It vanishes at $z_i=0$. Distinct insertions commute, so $\delta^2=0$. The kernel in $C^0$ is $K$. Multiplication by $P_j$ evaluated on the unmarked variables and the $k$ pairs $(z_i,z_i)$ commutes with $\delta$.

We claim that in degree $w$ this is the dual of a strand of a Koszul complex. Use variables $u_0,\ldots,u_w$ of bidegree $(1,0)$ and $v_0,\ldots,v_w$ of bidegree $(0,1)$, each of weight its index. Take the strand of bidegree $(r,s)$ and weight $w$ on the forms
\[
 F_l=\sum_{i+j=l}(1-t^iq^j)u_iv_j,\qquad 1\le l\le w.
\]
The exterior generator for $F_l$ has bidegree $(1,1)$ and weight $l$. A monomial in the $u_i,v_j$ records the exponents, including zeros, on the two lists of unmarked variables. Pair it with their coefficient in $f$. An increasing exterior product records the positive exponents on the marked variables in order. Symmetry and alternation make these coefficient pairings perfect. Inserting a pair with exponents $i,j$ contributes $1-t^iq^j$ to the coefficient at $z^{i+j}$. Deleting the corresponding exterior generator has the same sign as the insertion, proving the claim.

The forms are a regular sequence. A wholly zero list gives codimension at least $w+1$. For two nonzero lists the first nonzero indices $\alpha,\beta$ define finitely many locally closed strata. Put $l=\alpha+\beta$. There are already $l$ initial zeros. If $l\le w$, then $t^\alpha q^\beta=1$ by the first coefficient (automatic at $l=0$). For $l>0$ this requires both indices positive. In succession $F_{l+j}$ solves for $v_{\beta+j}$ with coefficient $u_\alpha(1-q^j)\ne0$, for $1\le j\le w-l$. This gives codimension at least $w$, attained on $u_0v_0\ne0$. The polynomial ring is Cohen--Macaulay, so height $w$ gives regularity. Exactness of the Koszul complex in positive degrees now gives
\[
             0\longrightarrow K\longrightarrow C^0\longrightarrow
             \cdots\longrightarrow C^b\longrightarrow0 .
\]

Removing $\prod_i z_i\prod_{i<j}(z_i-z_j)$ identifies $C^k$ with the ring of separately symmetric polynomials in the three blocks, shifted by $\binom{k+1}{2}$. Writing $(u;u)_k=\prod_{j=1}^k(1-u^j)$, the Euler sum gives
\[
 \Hilb K=\sum_{k=0}^b
 \frac{(-1)^k u^{\binom{k+1}{2}}}{(u;u)_{r-k}(u;u)_{s-k}(u;u)_k}=h_{r,s}.
\]
Appendix~\ref{app:euler} evaluates the sum.

We use the zero-fiber criterion of Sergeev and Veselov~\cite[Lem.~5.2, Thm.~5.1]{SV}. Put $R_0=r+s$. At a common zero of the polynomials $P_1,\ldots,P_{R_0}$, Newton's identities equate the multisets $\{qx_i,y_j\}$ and $\{x_i,ty_j\}$. Multiplication of their nonzero entries gives $q^{m}=t^{n}$, where $m,n$ count the nonzero entries of $X,Y$, respectively. A single positive count would give a root of unity. Off the bounded direct curves, the zero fiber is therefore the origin. These polynomials form homogeneous parameters in $R$, so $S$ is a polynomial ring and $R$ is finite over it. Its $S$-submodule $K$ is finite as well. With marked pairs the same zero-fiber argument applies to the three-block polynomial ring underlying $C^k$. The radical of $S_+$ there is its homogeneous maximal ideal, so its $S_+$-depth is its dimension $R_0-k$. The depth lemma down the exact sequence gives $\operatorname{depth}_{S_+}K=R_0$. A minimal graded free resolution over $S$ thus has length zero by Auslander--Buchsbaum.
\end{proof}

\section{Equality with the shifted-diagonal algebra and the degree bound}

On each weight of $\Lambda$ write $V_s$ for the span of the Schur functions $s_\lambda$ with $\ell(\lambda)\le s$, and $I_s$ for the span of the rest. Specialization $\pi_s$ to $s$ variables has kernel $I_s$. Let $G$ be the algebra automorphism $G(p_j)=g_jp_j$. For a diagram in the fat hook write $\mu$ for its top $r$ rows (padded with zeros) and $\eta$ for its remaining rows. The contribution of $X$-degree $|\mu|$ in $\Phi(s_\lambda)$ is
\begin{equation}\label{head}
        s_\mu(X)\,(-1)^{|\eta|}\pi_sG s_{\eta'}.
\end{equation}
Indeed the skew Schur expansion on a sum of alphabets leaves precisely the top $r$ rows at maximal degree. On the remaining alphabet $p_j$ takes the value $-g_jp_j(Y)$, so Schur conjugation followed by negation of the variables gives the indicated transpose and sign.

\begin{lemma}\label{lem:hook}
If $q^mt^n\ne1$ for all $1\le m\le r$, $1\le n\le s$, then $\Hilb A=h_{r,s}$ and $A=K$.
\end{lemma}
\begin{proof}
Sergeev and Veselov's Theorems~5.6 and~5.8 give this equality whenever $q^it^j\ne1$ for all $i,j>0$~\cite{SV}. To include the unbounded curves, first suppose no $q^it^j=1$ has $i\ge1$ and $1\le j\le s$. In the Hall-orthonormal Schur basis the matrix of $G$ is the inverse of the Macdonald Gram matrix $M$ with parameters $q,t$. This follows from the diagonal power-sum formula for the scalar product. In each weight put $E=\{\lambda:\ell(\lambda)\le s\}$. Jacobi's complementary-minor identity and Macdonald's norm formula give
\[
 \det G_{E,E}=\frac{\det M_{E^c,E^c}}{\det M}
 =\prod_{\lambda\in E}\prod_{\square\in\lambda}
       \frac{1-q^{a(\square)}t^{l(\square)+1}}
            {1-q^{a(\square)+1}t^{l(\square)}} ,
\]
where $a,l$ are arm and leg lengths~\cite[VI, (4.7), (6.19)]{Mac}. In fact $E^c$ is downward closed in dominance order, so the unitriangular orthogonal Macdonald basis gives the norm product on that subspace over $\C(q,t)$. The displayed identity specializes because $l+1\le s$ and every factor is nonzero. Thus $\pi_sG$ is injective on $V_s$. In a relation among the hook images, choose a top partition $\mu$ of greatest size among those with nonzero coefficients. The Schur functions $s_\mu(X)$ separate all such partitions in~\eqref{head}. For fixed $\mu$, the remaining diagrams give distinct $s_{\eta'}\in V_s$. Injectivity forces every coefficient with these top rows to vanish. Thus the hook images are independent, and $A\subseteq K$ and Lemma~\ref{lem:K} give equality in each weight.

If a positive inverse relation exists, every such pair is a multiple of its least pair. Outside the bounded rectangle either its second entry exceeds $s$, as above, or its first exceeds $r$. In the latter case exchange $(X,r,q)$ and $(Y,s,t)$, which rescales each $\Phi(p_j)$ by a nonzero scalar. The hook series is symmetric in $r,s$ by diagram transposition. Comparing dimensions with $K$ again gives the assertion.
\end{proof}

\begin{lemma}\label{lem:lower}
Suppose $(m,n)$ is the least positive solution of $q^mt^n=1$ and $m\le r$, $n\le s$. For $d=nr+ms+1-(m-1)(n-1)$, there is no relation in degree $k<d$, and $\dim\ker\Phi_d\le1$.
\end{lemma}
\begin{proof}
Fix the degree $j$ in the remaining rows of a diagram and a length bound $0\le v\le s$. In $H\ge\max(1,j)$ variables every partition $\lambda$ of $j$ has at most $H$ rows. The commuting Macdonald operators are dominance triangular in the Schur basis. Their joint diagonal entries are the elementary symmetric functions of the multiset $\{q^{\lambda_i}t^{H-i}\}_{i=1}^H$, padding $\lambda$ with zeros~\cite[VI, \S\S3--4]{Mac}. Downward closure in dominance order makes $I_s$ and $I_v$ invariant.

For the Hall inner product one has $\langle f,g\rangle_{q,t}=\langle G^{-1}f,g\rangle_{\rm Hall}$. Generic Macdonald self-adjointness of each operator $D$ gives $DG=GD^{\mathsf T}$. Its polynomial action has no poles in $q,t$ (the denominators in the variables cancel), and $G$ and $G^{-1}$ are regular here. Thus the identity specializes. Consider
\[
 W=V_v\cap G^{-1}I_s=\ker(\pi_sG|_{V_v}).
\]
The transpose $D^{\mathsf T}$ preserves $V_v=I_v^\perp$ and preserves $G^{-1}I_s$ by the identity. On $W$, $G$ intertwines its action with $D$ on a subspace of $I_s$. Choose a linear combination of the commuting operators separating their finitely many distinct joint diagonal entries. For each eigenvalue its generalized eigenspace on $W$ has dimension at most its multiplicity both on $V_v$ for the transpose and on $I_s$ for the original operator. The action on $V_v$ is dual to that on $\Lambda_j/I_v$, with indices of length at most $v$. The action of $D$ on $I_s$ has indices of length greater than $s$. Consequently $\dim W$ is at most the number of partitions $\alpha$ of $j$ of length $\ell_\alpha\le v$ that share a multiset $\{q^{\alpha_i}t^{-i}\}_{i=1}^H$ with some partition $\beta$ of $j$ of length $\ell_\beta>s$.

We claim that any two such partitions satisfy
\begin{equation}\label{eq:count}
 \ell_\alpha\ge n,\qquad j\ge m(\ell_\beta-\ell_\alpha)+\ell_\alpha.
\end{equation}
A match in rows $i,i'$ gives $(\alpha_i-\beta_{i'},i'-i)\in\mathbb Z(m,n)$. Thus matches stay in each residue class $c$ modulo $n$. Number its rows $i=c+(h-1)n$ by $h=1,2,\ldots$, with $1\le c\le n$. In that class the multisets of $\alpha_i+mh$ and $\beta_i+mh$ coincide. Subtracting the same sum of $mh$ shows that the class has the same total number of boxes in the two diagrams. If $\ell_\alpha<n$, the class of row $\ell_\alpha+1$ has positive total only in $\beta$, a contradiction.

Let $u_c,v_c$ count the positive rows of $\alpha,\beta$ in class $c$. The positive rows are initial segments, so $1\le u_c\le v_c$. Cancel the identical zero-row contributions at positions $h>v_c$. The last positive row of $\beta$ gives a value greater than $mv_c$. Its partner in $\alpha$ must occur at $h\le u_c$ and has at least $m(v_c-u_c)+1$ boxes. The other $u_c-1$ rows have at least one box each. Summing over the classes proves~\eqref{eq:count}.

Since $d<(r+1)(s+1)$, every diagram in degree $k\le d$ lies in the hook. In a nonzero relation choose top rows $\mu$ of maximum size and put $\ell_0=\mu_r$. For these top rows the transposed remaining diagrams in~\eqref{head} give a nonzero vector of $V_{\min(\ell_0,s)}$ killed by $\pi_sG$. Its degree is $j=k-|\mu|$. The spectral bound supplies $\alpha,\beta$ as above. Since $|\mu|\ge r\ell_0$, \eqref{eq:count} gives
\[
 k\ge r\ell_0+m(\ell_\beta-\ell_\alpha)+\ell_\alpha
 =d+r(\ell_0-\ell_\alpha)+(r-m+1)(\ell_\alpha-n)+m(\ell_\beta-s-1).
\]
Every term after $d$ is nonnegative. At equality $\mu=(n^r)$, $\ell_\alpha=n$ and $\ell_\beta=s+1$. Now $u_c=1$ and the sole part in class $c$ must be $m(v_c-1)+1$. The first $s+1$ rows determine every $v_c$, hence at most one $\alpha$ can contribute. The kernel for these fixed top rows has dimension at most one. Projection to their coefficients is injective on relations of degree $d$, since any nonzero relation must include these same top rows. This gives the multiplicity bound.
\end{proof}

\section{Existence by polynomial reversal}\label{sec:reversal}

Put $N=nr+ms$. For each $j\ge1$ multiply $\Phi(p_j)$ by $\sum_{i=0}^{n-1}t^{ij}\ne0$. Using $q^m=t^{-n}$ gives the ordinary $j$th power sum of $N$ entries,
\[
  t^i x_k\quad(0\le i<n,\ 1\le k\le r),\qquad
  t^n q^i y_l\quad(0\le i<m,\ 1\le l\le s).
\]
Substituting the rescaled power sums into the elementary symmetric function $e_{N+1}$ gives a nonzero relation of degree $N+1$. Its degree equals $d$ when $m=1$ or $n=1$. For $n=1$ this is Sergeev and Veselov's factorization through an alphabet of size $r+ms$~\cite[remark after Cor.~5.7]{SV}. Exchanging the lists gives $m=1$. They also gave the Jack analogue~\cite[Rem.~2 after Thm.~2]{SVjack}. For $m,n>1$, the required degree is smaller.

\begin{lemma}\label{lem:upper}
Suppose $(m,n)$ is the least positive solution of $q^mt^n=1$, with $1<m\le r$ and $1<n\le s$. Then $\ker\Phi_d\ne0$ for $d=nr+ms+1-(m-1)(n-1)$.
\end{lemma}
\begin{proof}
Put $\varepsilon=(m-1)(n-1)-1$, so $\varepsilon\ge0$ and $d=N-\varepsilon$. Take the polynomial ring in the elementary coefficients of $C(z)=\prod_{i=1}^n(1-c_i z)$ and $E(z)=\prod_{j=1}^m(1-b_j z)$, graded by their indices. Form the quotient $B$ by the coefficient equations
\begin{equation}\label{wheel}
                   C(z)E(z)=C(tz)E(qz).
\end{equation}
The constant and top coefficients agree identically. Set $Z=e_n(c)^r e_m(b)^s$, of weight $N$. The other $m+n-1$ equations together with $Z$ have just the origin as common zero. Match the nonzero entries on the two sides as in Sergeev and Veselov's common-zero test~\cite[Lem.~5.2, Thm.~5.1]{SV}, also used for these sums by Etingof and Rains~\cite[Prop.~3.1, Thm.~3.2(i)]{ER}. Each cycle in the matching gives $t^u q^v=1$, counting its multipliers of either type. Both counts are positive, and the least pair forces $u\ge n,v\ge m$. One cycle uses all entries, so any nonzero solution has $Z\ne0$.

These homogeneous parameters form a regular sequence in the polynomial ring. In particular $Z$ is a nonzero divisor in $B$, and
\[
       \Hilb(B/ZB)=(1-u^N)\frac{(u;u)_{m+n-1}}{(u;u)_m(u;u)_n}
\]
is a monic polynomial of degree $N+\varepsilon$. In the graded localization $B_{\rm loc}=B[1/Z]$, successive multiplications by $Z$ give
\[
 \dim (B_{\rm loc})_h-\dim B_h=\sum_{i\ge1}\dim (B/ZB)_{h+iN}.
\]
Thus $(B_{\rm loc})_h=B_h$ for $h>\varepsilon$, while $(B_{\rm loc})_{\varepsilon}$ has one more dimension than $B_{\varepsilon}$. The substitutions $c_i\mapsto t^{-1}/c_i$ and $b_j\mapsto q^{-1}/b_j$ define a grading-reversing involution $\iota$ of the separately symmetric polynomial ring localized at $e_n(c)e_m(b)$. For example, $e_j(c)$ goes to $t^{-j}e_{n-j}(c)/e_n(c)$. Reversal of the polynomials in~\eqref{wheel}, followed by division by their common leading coefficient, interchanges the two sides for the new alphabets. Thus the substitution preserves the localized coefficient ideal and descends to $B_{\rm loc}$. The map $Z\iota$ identifies $(B_{\rm loc})_{\varepsilon}$ with $(B_{\rm loc})_d$.

Since $N\ge2mn>2\varepsilon$, we obtain
\begin{equation}\label{diff}
                         \dim B_d=\dim B_{\varepsilon}+1 .
\end{equation}

Logarithms of~\eqref{wheel} give $p_h(b)=-g_hp_h(c)$. Newton's identities now show that the $p_h(c)$ generate $B$. The tensor
\[
 U_d=[z^d]\exp\left(-\sum_{h\ge1}p_h(c)p_h z^h/h\right)
    =\sum_{\rho\vdash d}(-1)^{\ell(\rho)}p_\rho(c)p_\rho/z_\rho
\]
induces an injection $B_d^*\to\Lambda_d$ by contraction, since its coefficients span $B_d$. Here $z_\rho=\prod_i i^{\nu_i}\nu_i!$ for part multiplicities $\nu_i$. Applying $\Phi$ to the exponential gives the polynomial
\[
         \prod_{i,k}(1-c_i x_kz)\prod_{j,l}(1-b_j y_lz).
\]
Its coefficient at $d=N-\varepsilon$ is the product of its top coefficient $(-1)^NZ(\prod_k x_k)^n(\prod_l y_l)^m$ and the coefficient at $\varepsilon$ in the product with inverse roots and variables. To see where each coefficient in $X,Y$ lies, first form that degree-$\varepsilon$ coefficient using $tc_i,qb_j$ and $x_k^{-1},y_l^{-1}$. Its Laurent monomial coefficients belong to $B_{\varepsilon}$ by homogeneity. On the split alphabets $\iota(tc_i)=1/c_i$ and $\iota(qb_j)=1/b_j$, so applying $\iota$ to the coefficients gives the inverse roots. Thus the coefficients after $\Phi$ lie in $Z\iota(B_{\varepsilon})$ in $(B_{\rm loc})_d$. The inclusion $B_d\subset (B_{\rm loc})_d$ is injective. The composite $B_d^*\to\Lambda_d\to R_d$ has rank at most $\dim B_{\varepsilon}$, so~\eqref{diff} gives a relation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
If $q^m\ne t^{\pm n}$ for all bounded pairs, Lemma~\ref{lem:hook} gives $A=K$ and Lemma~\ref{lem:K} makes it free over $S$ with series $h_{r,s}$. If a bounded pair satisfies $q^m=t^n$, finite generation fails, as in the proof of the corollary.

If a bounded pair satisfies $q^mt^n=1$, Lemma~\ref{lem:lower} excludes earlier relations and gives multiplicity at most one in degree $d$. The rescaled $e_{N+1}$ above supplies one when $m=1$ or $n=1$, and Lemma~\ref{lem:upper} supplies one otherwise. All partitions of $d$ lie in the hook because $d<(r+1)(s+1)$. The relation therefore makes $\dim A_d$ smaller than the coefficient of $u^d$ in $h_{r,s}$. This proves necessity for both criteria. Lemma~\ref{lem:hook} gives sufficiency for the Hilbert-series criterion even at a direct equality.
\end{proof}

\section{Cohen--Macaulayness on the inverse curves}\label{sec:cm}

Throughout this section $(m,n)$ is the least positive solution of $q^mt^n=1$, with $m\le r$, $n\le s$, and $N=nr+ms$. Then $R$ is finite over $S$ (Lemma~\ref{lem:K}), since a bounded direct equality would make $q,t$ roots of unity. By Section~\ref{sec:reversal}, $\sum_{i<n}t^{ij}\Phi(p_j)$ is the $j$th power sum of the $N$ entries listed there. Hence $A$ is the coordinate ring of the image of the finite map
\[
 \mu:\C^r/\Sym_r\times\C^s/\Sym_s\to\C^N/\Sym_N
\]
sending $(X,Y)$ to the unordered tuple of entries.

\begin{proof}[Proof of Theorem~\ref{thm:cm}(i) and (iii)]
If $(m,n)=(1,1)$, then $N=r+s$, so $A$ is generated by $P_1,\ldots,P_{r+s}$. In case (iii), $N=r+s+1$ and $A=S[P_N]$. A general tuple has one decomposition into strings, so $\mu$ is birational and $A$, like $R$, has rank $N-1$ over $S$. The minimal polynomial of $P_N$ thus has degree $N-1$, with coefficients in the integrally closed ring $S$.
\end{proof}

\begin{lemma}\label{lem:codimone}
If $(m,n)\notin\{(1,1),(1,2),(2,1)\}$, then $(K/A)_{\mathfrak p}=0$ for every prime $\mathfrak p$ of $A$ of height at most one.
\end{lemma}

We prove it in Appendix~\ref{app:codimone}. In outline, choose on each divisor of $\operatorname{Spec}A$ a point $z$ whose preimages have at most one vanishing coordinate or pair of coordinates with ratio in $\Gamma=\{q^at^b\}$. The entries of $z$ split into classes (the $\Gamma$-cosets and zero), all but at most one carrying one string. Away from $(1,2),(2,1)$ no trade of such strings for strings of the other color can be compensated, so each class has fixed numbers of $x$- and $y$-strings over the whole fiber. The completions of $A$ and $K$ at $z$ then split over the classes, and the only mixed class has rank $(1,1)$, where Lemma~\ref{lem:hook} gives $A=K$.

\begin{proof}[Proof of Theorem~\ref{thm:cm}(ii)]
The domain $K\subseteq R$ is finite over $A$, and $K\ne A$ because $\dim A_d<\dim K_d$ by Theorem~\ref{thm}. Let $\mathfrak p$ be a minimal prime of the support of $K/A$. It has height at least two by Lemma~\ref{lem:codimone}, and $(K/A)_{\mathfrak p}$ has depth zero. Nonzero elements of $\mathfrak p$ are nonzerodivisors on $K$, so $K_{\mathfrak p}$ has positive depth. If $A_{\mathfrak p}$ had depth at least two, the sequence $0\to A_{\mathfrak p}\to K_{\mathfrak p}\to(K/A)_{\mathfrak p}\to0$ would give $(K/A)_{\mathfrak p}$ positive depth. So $A$ fails $S_2$ at $\mathfrak p$. Since $K$ is Cohen--Macaulay (Lemma~\ref{lem:K}) and agrees with $A$ in codimension one, it is the $S_2$-ification of $A$.
\end{proof}

\section{Equal strings}\label{sec:strings}

Throughout this section $m\ge2$, $t=q^{-m}$ and $N=r+ms$. Write $x=(x_1,\ldots,x_N)$ and let $s_i$ exchange $x_i$ and $x_{i+1}$. We work over a field $F$ of characteristic zero containing $q$: below $F$ is $\C$, the field $\C(q)$ with $q$ an indeterminate, or $\C((h))$ with $q=1+h$. Define $Z_q\subseteq F^N$ and its ideal $J_q\subseteq F[x]$ as in the introduction, over $F$.

Up to order, the points of $Z_q$ are the entries of Section~\ref{sec:reversal} after rescaling each $y_l$. A symmetric polynomial vanishes on $Z_q$ exactly when it vanishes on all such tuples. So, with $\Lambda^N=\C[x]^{\Sym_N}$,
\begin{equation}\label{eq:symquot}
 A\cong\Lambda^N/(J_q\cap\Lambda^N),\qquad A^{\rm rat}\cong\Lambda^N/(J_1\cap\Lambda^N).
\end{equation}
In each degree $d$, $(J_q)_d$ and $(J_q\cap\Lambda^N)_d$ are the kernels of the evaluations on the subspaces, matrices with entries in $\mathbb Z[q]$.

On $F[x]$ consider the operators
\[
 \mathcal T_i=qs_i+(q-1)x_{i+1}\frac{s_i-1}{x_i-x_{i+1}},\qquad
 U_i=q\mathcal T_i^{-1}=s_i+(q-1)x_i\frac{s_i-1}{x_i-x_{i+1}},
\]
$(\omega f)(x)=f(tx_N,x_1,\ldots,x_{N-1})$ and $O=\omega U_1\cdots U_{N-1}$. The $\mathcal T_i$ satisfy the braid relations and $(\mathcal T_i-q)(\mathcal T_i+1)=0$, so they define an action of the Hecke algebra $H_N(q)$ of $\Sym_N$. They are Dunkl's $T_i$ with Hecke parameter $q$, and $O$ is Cherednik's operator $\xi_N$ in Dunkl's notation, whose $w$ is our $\omega$~\cite[\S1]{Du}. With the parameters $(t,q)$ of~\cite{Kas} equal to our $(q,t)$ and $q^{1/2}$ adjoined, $\mathcal T_i=q^{1/2}T_i$, $U_i=q^{1/2}T_i^{-1}$ and $O=q^{(N-1)/2}Y_N$ for Kasatani's $T_i$ and $Y_N$~\cite[\S2.2]{Kas}. On the curve $t^{k+1}q^{r-1}=1$ of~\cite{Kas} with $(k,r)=(m-1,2)$, $J_q$ consists of the polynomials in Kasatani's ideal $I^{(m-1,2)}_s$~\cite[Def.~6.1]{Kas}, with each string ordered by increasing index as in~\cite[Def.~3.1]{Kas} (Appendix~\ref{app:strings}).

\begin{lemma}\label{lem:stable}
For $q\ne1$ the ideal $J_q$ is stable under $\mathcal T_i^{\pm1}$ and $\omega^{\pm1}$. For every $f\in F[x]$, $(O-1)f$ is divisible by $x_N$, and if $f\in J_q$ the quotient lies in $J_q$.
\end{lemma}

We call $J_q$ the wheel ideal: $J_q\C[x^{\pm1}]$ is Kasatani's multi-wheel ideal $I^{(m-1,2)}_s$, the Laurent polynomials vanishing on the points with $s$ disjoint wheels, here strings~\cite[Def.~6.1]{Kas} (Appendix~\ref{app:strings} fixes the order). Over $\C(u)$~\cite[\S3]{Kas} its stability is~\cite[Thm.~6.3]{Kas}. Appendix~\ref{app:strings} proves Lemmas~\ref{lem:stable} and~\ref{lem:limit}. Let $D_N=\partial_N-\frac1m\sum_{k<N}\frac{1-s_{kN}}{x_N-x_k}$, where $s_{kN}$ exchanges $x_k$ and $x_N$. Up to conjugation by $\Sym_N$ this is the Dunkl operator of the rational Cherednik algebra $H_c(\Sym_N)$ at $c=1/m$ in the convention of~\cite[\S2.1]{ES}. The operator $(1-O)/x_N$ is the last $q$-Dunkl operator of Baker and Forrester~\cite[(3.1)]{BF}, which is Definition~9 of~\cite{Du}, with their $(q,t)$ our $(t,q)$. Their limit $\lim_{t\to1}(1-O)/((1-t)x_N)=D_N$, with their $\alpha=-m$, is displayed below~\cite[(3.1)]{BF}. Lemma~\ref{lem:limit} states it over $\C[[h]]$, where $1-t\equiv mh$ modulo $h^2$; its use for the ideal of strings in Lemma~\ref{lem:limitideal} is new.

\begin{lemma}\label{lem:limit}
Over $\C[[h]]$ with $q=1+h$, $O\equiv1-mh\,x_ND_N$ modulo $h^2$, as operators on $\C[[h]][x]$.
\end{lemma}

Put $\mathfrak o=\C[[h]]$, $\mathfrak K=\C((h))$ and $q=1+h$, and let $J_{\mathfrak o}=J_{1+h}\cap\mathfrak o[x]$, with $J_{1+h}\subseteq\mathfrak K[x]$. Let $L\subseteq\C[x]$ be the image of $J_{\mathfrak o}$ at $h=0$.

\begin{lemma}\label{lem:limitideal}
$L=J_1$, the ideal of $X_m^s$. In each degree, $\dim L_d=\dim_{\mathfrak K}(J_{1+h})_d$.
\end{lemma}
Appendix~\ref{app:strings} proves Lemma~\ref{lem:limitideal} from Lemmas~\ref{lem:stable} and~\ref{lem:limit} and Etingof and Stoica's classification.

\begin{proof}[Proof of Theorem~\ref{thm:strings}]
For $q$ not a root of unity of order at most $N$, the element $e=\sum_w\mathcal T_w/\sum_wq^{\ell(w)}$ of $H_N(q)$ is an idempotent with $\mathcal T_ie=qe$. Its image on $F[x]$ is $\{f:\mathcal T_if=qf\}$, which is $F[x]^{\Sym_N}$, since $\mathcal T_if-qf=(s_if-f)(qx_i-x_{i+1})/(x_i-x_{i+1})$. Over $\mathfrak o$ the denominator is a unit, and $e$ acts on the free module $M=\mathfrak o[x]_d/(J_{\mathfrak o})_d$. So $eM$ is free. By~\eqref{eq:symquot} and Lemma~\ref{lem:limitideal}, its rank is $\dim_{\mathfrak K}(\mathfrak K[x]^{\Sym_N}/J_{1+h}\cap \mathfrak K[x]^{\Sym_N})_d$, and its fibre at $h=0$ is $(\Lambda^N/J_1\cap\Lambda^N)_d=A^{\rm rat}_d$.

The evaluation matrix on $\Lambda^N_d$ has entries in $\mathbb Z[q]$ and $1+h$ is transcendental over $\mathbb Q$. So its rank over $\mathfrak K$ is its rank over $\mathbb Q(q)$, and over the field $\C(u)$ of rational functions. Now fix $q\in\C^\times$ of infinite order and let $\mathcal O$ be the local ring of $\C[u]$ at $u=q$. By Lemma~\ref{lem:flat} (Appendix~\ref{app:wheels}; Appendix~\ref{app:pointwise} gives an independent proof for $(r,s,m)=(3,2,3)$), $J_q$ is the image at $u=q$ of $J_u\cap\mathcal O[x]$. The symmetrizer is defined over $\mathcal O$, so as above the fibre at $u=q$ of $e\bigl(\mathcal O[x]_d/(J_u\cap\mathcal O[x])_d\bigr)$, which is $A_d$ by~\eqref{eq:symquot}, has dimension equal to the rank over $\C(u)$, that is $\dim A^{\rm rat}_d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wheelcm}]
Parts (i) and (ii) are proved in Appendix~\ref{app:wheels}. For (i), a nonzero $\operatorname{Ext}^j_{\C[x]}(B_q,\C[x])$ supported at the origin would, by graded local duality, give a nonzero $H^i_{\mathfrak m}(B_q)$ killed by a power of $\mathfrak m$, contradicting Lemmas~\ref{lem:bef} and~\ref{lem:loccoh}. So its support meets $x\ne0$, where the local model of Lemma~\ref{lem:localmodel} has fewer variables and does not depend on $q$, and induction applies. For (ii), the limit $q\to1$ and the results of Etingof, Gorsky and Losev give Cohen--Macaulayness for transcendental $q$, and (i) transfers it.

For (iii), let $m=2$, so $t=q^{-2}$. By Section~\ref{sec:reversal}, after rescaling $Y$, the power sums $p_j$ in $N$ variables restrict on each subspace of $Z_q$ to nonzero multiples of $P_j$, evaluated at its $r$ free and $s$ string coordinates. There is no bounded direct equality, since $q^a=t^b$ would give $q^{a+2b}=1$. So by Lemma~\ref{lem:K}, $R$ is finite over $S$, and the only common zero of $p_1,\ldots,p_{r+s}$ on $Z_q$ is the origin. Thus $p_1,\ldots,p_{r+s}$ is a homogeneous system of parameters for $B_q$, which has dimension $r+s$ and is Cohen--Macaulay by (ii), so $B_q$ is free over $\C[p_1,\ldots,p_{r+s}]$. The symmetrizer $e$ of the proof of Theorem~\ref{thm:strings} commutes with symmetric polynomials and preserves $J_q$, and $eB_q$ is the image of $\Lambda^N$, which is $A$ by~\eqref{eq:symquot}. So $A$ is a graded direct summand of a free graded module over $\C[p_1,\ldots,p_{r+s}]$, which corresponds to $S$, and is therefore free.
\end{proof}

\begin{appendices}
\section{Examples and computational verification}\label{app:example}

Freeness alone can survive the drop in the first degree. In ranks $(1,1)$, Etingof and Rains proved pointwise freeness with series $h_{1,1}$ for $q\ne t^{\pm1}$, with basis $1,P_3$ over $\C[P_1,P_2]$~\cite[Lems.~2.2--2.3, Thm.~2.4(i)]{ER}. At the excluded value $t=q^{-1}$, $\Phi(p_j)=x^j+(y/q)^j$, so $A=S$ is free, with $\dim A_3=2$, and $\Phi(e_3)=0$ for the third elementary symmetric function (Section~1).

\begin{proposition}\label{prop:example}
For $r=s=2$, $q=2$, $t=-1/2$, the space of relations in weight eight is spanned, in the elementary symmetric functions of $\Lambda$, by
\[
                 225e_8-98e_7e_1+36e_6e_2-8e_5e_3.
\]
\end{proposition}
\begin{proof}
The least pair is $(2,2)$ since $qt=-1$, so Theorem~\ref{thm} gives uniqueness. For the coefficients, the program \texttt{checks/relations.py}, first published in the \href{https://github.com/6/clank-lab/tree/deformed-newton-sums-v1/results/deformed-newton-sums}{version-one result folder in \texttt{6/clank-lab}}, constructs $\Phi(e_j)$ successively from $j e_j=\sum_{i=1}^j(-1)^{i-1}e_{j-i}p_i$ and expands the displayed expression in four labeled variables over $\mathbb Q$. Every coefficient vanishes. Commands, software versions and running times for all programs of the paper are in \texttt{checks/README.md} of the result folder. Independently of this substitution it computes the ranks of the moment products through weight eight by rational elimination. All earlier columns are independent, and the 22 columns in weight eight have rank 21.
\end{proof}
The same command checks three further examples. The second is in the two-variable range of Etingof and Rains~\cite[Thm.~2.4(i)]{ER}.
\begin{center}
\begin{tabular}{@{}lll@{}}
$(r,s;q,t)$ & Parameter equality & Degree of the first relation\\ \hline
$(1,1;2,1/2)$ & bounded inverse, $(m,n)=(1,1)$ & $3$\\
$(1,1;4,1/2)$ & unbounded inverse, $(m,n)=(1,2)$ & $4$, the rectangle\\
$(2,2;2,2)$ & bounded direct, $q=t$ & $9$, the rectangle
\end{tabular}
\end{center}
These are exact checks of finite examples. The general theorem has a written proof. There is no Lean proof.

\begin{proposition}\label{prop:module}
Let $r=s=2$ and $qt=-1$ with $q\in\{2,3,3/2\}$. As a module over $S$, $A$ has minimal generators $1,P_5,P_6,P_7,P_5P_6,P_5P_7,P_6P_7$, of degrees $0,5,6,7,11,12,13$, and a single relation, of degree $18$. Hence $A$ has depth three and
\[
 \Hilb A=\frac{1+u^5+u^6+u^7+u^{11}+u^{12}+u^{13}-u^{18}}{(1-u)(1-u^2)(1-u^3)(1-u^4)} .
\]
\end{proposition}
\begin{proof}
Here $(m,n)=(2,2)$ and $N=8$, so $A$ is generated by $P_1,\ldots,P_8$ by Section~\ref{sec:cm}. The parameters are rational, so $S$ and $A$ are obtained by extending scalars from $S_{\mathbb Q}=\mathbb Q[P_1,\ldots,P_4]$ and $A_{\mathbb Q}=\mathbb Q[P_1,\ldots,P_8]$, inside $\mathbb Q[X,Y]$, which is free of rank $24$ over $S_{\mathbb Q}$. Extension of scalars to $\C$ is flat, so a minimal graded presentation of $A_{\mathbb Q}$ over $S_{\mathbb Q}$ gives one of $A$ over $S$. The Singular program \texttt{checks/inverse\_curves.sing} computes $S$-coordinates by normal forms modulo the ideal generated by the differences $z_j-P_j$, $j\le4$, in a block order. It verifies that the $S_{\mathbb Q}$-span of the monomials in $P_5,\ldots,P_8$ of degree at most $14$ is closed under multiplication by $P_5,\ldots,P_8$, so it equals $A_{\mathbb Q}$. It then computes minimal generators and their syzygies exactly over $\mathbb Q$. The syzygy module is free of rank one, generated in degree $18$. Degrees alone do not identify the generators, since $P_5P_7$ and $P_6^2$ both have degree $12$. The program therefore also reduces the $S$-coordinates of every spanning monomial against a Gr\"obner basis of the $S$-span of the seven displayed elements and finds zero remainders. So these elements generate $A$, and since their degrees are those of a minimal generating set, they generate it minimally.
\end{proof}

Theorem~\ref{thm:cm}(ii) gives $\dim K/A\le2$ here. Equality follows from the computed series: with $\Hilb K=h_{2,2}$, whose numerator over the same denominator is $1+u^5+u^6+u^7+u^8+u^{10}$, the numerator of $\Hilb(K/A)$ is $u^8+u^{10}-u^{11}-u^{12}-u^{13}+u^{18}$. It has a double zero at $u=1$, with second derivative $54$ there, so $K/A$ has dimension two. The same program treats the cases below. A dash means that $A$ is free over $S$.
\begin{center}
\begin{tabular}{@{}llll@{}}
$(r,s;q,t)$ & Least pair & Degrees of generators & Relation\\ \hline
$(1,3;8,1/2)$ and $(3,1;2,1/8)$ & $(1,3)$, $(3,1)$ & $0,5,6,10,11$ & $14$\\
$(2,2;4,1/2)$ and $(2,2;2,1/4)$ & $(1,2)$, $(2,1)$ & $0,5,6,10,11,12$ & --\\
$(1,2;4,1/2)$ and $(2,1;2,1/4)$ & $(1,2)$, $(2,1)$ & $0,4,8$ & --\\
$(2,2;2,1/2)$ & $(1,1)$ & $0$ & --\\
$(2,2;2,3)$ & none & $0,5,6,7,8,10$ & --
\end{tabular}
\end{center}
The first row illustrates Theorem~\ref{thm:cm}(ii) for pairs with a coordinate equal to one. The rows with least pairs $(1,2)$ and $(2,1)$ show that $A$ can be Cohen--Macaulay at these excluded pairs. There the Hilbert series shows that $K/A$ has dimension $r+s-1$, so Lemma~\ref{lem:codimone} fails. In the row with least pair $(1,1)$, $A=S$ and $K/A$ has rank $5$ over $S$, so its support is everything. In the last row, off the curves, no finite alphabet bounds the generators. There the program computes the subalgebra generated by $P_1,\ldots,P_{10}$ and finds the series $h_{2,2}$. This subalgebra lies in $A\subseteq K$, and $\Hilb K=h_{2,2}$ by Lemma~\ref{lem:K}, so all three coincide.

\begin{proposition}\label{prop:free}
Let $qt^2=1$. Suppose that $r+s\le4$ and $t\in\{1/2,2,-2,-1/3,3/2\}$, or that $(r,s)=(3,2)$ and $t\in\{1/2,-2,3/2\}$. Then $A$ is free over $S$ with basis the monomials in $P_{r+s+1},\ldots,P_N$ of total degree at most $s$ in these variables, that is, with at most $s$ factors. The same holds on $q^2t=1$ with the lists exchanged, for $q$ in the same set.
\end{proposition}
\begin{proof}
Here $N=2r+s$. After rescaling $Y$, Section~\ref{sec:cm} shows that $P_j$ is a nonzero multiple of the $j$th power sum of the entries $x_i,tx_i,y_l$, so $A$ is generated by their elementary symmetric functions $e_1,\ldots,e_N$, and $S=\C[e_1,\ldots,e_{r+s}]$. Since $N<2(r+s+1)$, no term of Newton's identities in degree $k\le N$ contains two factors $P_j$ with $j>r+s$. So they write each $e_k$ with $k>r+s$ as a nonzero multiple of $P_k$ plus an $S$-combination of $1,P_{r+s+1},\ldots,P_{k-1}$. This change and its triangular inverse both preserve, for each $k$, the $S$-span of the products of at most $k$ factors of index above $r+s$. So the stated monomials and the corresponding monomials in the $e_k$ have the same $S$-span. The $e_k$ are polynomials in the elementary symmetric functions of $X$ and $Y$, which generate a polynomial ring free of rank $\binom{r+s}{r}$ over $S$. For general $(X,Y)$ the only ratios $t$ between distinct entries are those of the $r$ pairs $(x_i,tx_i)$, so the entries have exactly one decomposition into $r$ pairs of ratio $t$ and $s$ single entries. Thus the map $\mu$ of Section~\ref{sec:cm}, defined in the same way when the pair is unbounded, is generically injective, hence birational in characteristic zero, and $A$ has the same rank $\binom{r+s}{r}$ over $S$ as $R$. The Singular program \texttt{checks/pair\_strings.sing} computes coordinates over $\mathbb Q$ as before; scalars extend to $\C$ as in Proposition~\ref{prop:module}. For $r+s\le4$ it verifies that the monomials in $e_{r+s+1},\ldots,e_N$ of total degree at most $s$ have no syzygy and span an $S$-module closed under multiplication by $e_{r+s+1},\ldots,e_N$, which is therefore $A$. For $(r,s)=(3,2)$ the full Gr\"obner basis of the module is too large, and the program checks spanning but not independence. There it truncates the Gr\"obner basis computation once, at the largest degree of the tested products, and reduces every product against the result. Singular warns that a truncated list need not be a standard basis, but each zero remainder still writes the product in the span, since every reducer lies in the module. The $\binom{r+s}{r}$ monomials then span the torsion-free module $A$ of rank $\binom{r+s}{r}$, so they are independent and form a basis. On $q^2t=1$ the entries are $x_i$, $ty_l$ and $tqy_l$, so the same computation applies with $q$ in place of $t$.
\end{proof}

For $r=s=2$ the numerator of the Hilbert series over $\prod_{j\le4}(1-u^j)$ is $1+u^5+u^6+u^{10}+u^{11}+u^{12}$. It first differs from the fat-hook numerator in degree $7$, the degree $d$ of Theorem~\ref{thm}.

For $r=2$ and every $s\ge2$, the Hilbert series that this basis predicts on $qt^2=1$ agrees at a generic parameter with the one given by the two-pair ideal $I_N$ of Kasatani, Miwa, Sergeev and Veselov. Put $N=s+4$, $x=u^{N-1}$, $y=u^N$ and $D_k=\prod_{j=1}^k(1-u^j)$. Their formula for the character of $I_N$~\cite[(61)]{KMSV} gives $D_N\,\mathrm{ch}\,I_N=1-(1-x)(1-y)\sum_{i+j\le s}x^iy^j$, with $i,j\ge0$. So the image, whose coordinate ring is the quotient by $I_N$, has Hilbert series $1/D_N-\mathrm{ch}\,I_N=\sum_{i+j\le s}x^iy^j/D_{N-2}$. This comparison does not show that the monomials span, and it does not reach individual parameters. Freeness on $qt^2=1$ and $q^2t=1$ is known for all $r,s\ge1$ at every parameter of infinite order (Theorem~\ref{thm:wheelcm}(iii)).

The monomial basis is known for $r=1$ or $s=1$ and in the cases of Proposition~\ref{prop:free}. We ask, for all $r,s\ge1$ on $qt^2=1$, whether the monomials $\prod_{j=1}^{N-r-s}P_{r+s+j}^{\alpha_j}$ with $\sum_j\alpha_j\le s$ form a basis over $S$. The bound is on the number of factors, not on the degree. Theorem~\ref{thm:cm}(iii) gives this basis for $r=1$ and $s\ge2$, and Etingof and Rains's basis $1,P_3$ gives it for $r=s=1$. For $s=1$ and every $r$, multiplying $h_{r,1}$ (Appendix~\ref{app:euler}) by $D_{r+1}$ gives $1+u^{r+2}+\cdots+u^{2r+1}$, the Hilbert series of $A/S_+A$. Here $A$ is generated by $P_1,\ldots,P_{2r+1}$, and a product of two generators of index above $r+1$ has degree at least $2(r+2)$, so in each of these degrees $P_j$ alone spans $A/S_+A$. By graded Nakayama and the rank, $1,P_{r+2},\ldots,P_{2r+1}$ is a basis over $S$, as asked. The transposed case follows in the same way. On $q^2t=1$ the question is the same with $\sum_j\alpha_j\le r$.

\section{The Euler sum for the hook}\label{app:euler}

Write $(a;u)_r=\prod_{i=0}^{r-1}(1-au^i)$ and use the subscript $\infty$ for the infinite product. Sum the Euler expression in Lemma~\ref{lem:K} against $v^rz^s$ for $r,s\ge0$. The three sums over $r-k,s-k,k$ respectively give $1/(v;u)_\infty$, $1/(z;u)_\infty$ and $(uvz;u)_\infty$ by the formal $q$-binomial theorem. For the hook expression, fixing $\lambda_{r+1}=i$ leaves $r$ unrestricted top row increments and a partition of width at most $i$ below row $r+1$. Thus
\[
 h_{r,s}(u)=\frac{1}{(u;u)_r}\sum_{i=0}^s\frac{u^{(r+1)i}}{(u;u)_i}.
\]
Summing over $s$ with weight $z^s$ gives $1/[(u;u)_r(1-z)(zu^{r+1};u)_\infty]$. Since $(zu^{r+1};u)_\infty=(zu;u)_\infty/(zu;u)_r$, the remaining sum over $r$ is
\[
 \frac{1}{(z;u)_\infty}\sum_{r\ge0}\frac{(zu;u)_rv^r}{(u;u)_r}
 = \frac{(uvz;u)_\infty}{(z;u)_\infty(v;u)_\infty}
\]
by a second application of the $q$-binomial theorem.

\section{Conventions and earlier first relations}\label{app:credit}
Etingof and Rains's Proposition~3.1 and Theorem~3.2(i) give Sergeev and Veselov's finite-generation criterion~\cite[Thm.~5.1, Lem.~5.2]{SV} for $A$. Sergeev and Veselov identified the relations and proved $A=K$ when $q^it^j\ne1$ for all $i,j>0$~\cite[Thms.~5.6, 5.8]{SV}.

With their parameters $(t^{-1},q)$ and alphabets $(X/t,Y)$, Sergeev and Veselov's map sends $p_j$ to $t^{-j}\Phi(p_j)$, so the two maps have the same kernel in each degree. Their non-special parameter hypothesis becomes $q^it^j\ne1$ for all $i,j>0$. Their kernel has basis their Macdonald functions $P_\lambda(\,\cdot\,;t^{-1},q)$ outside the hook, beginning with its missing rectangle~\cite[Thm.~5.6]{SV}. Their notation inverts the second parameter of Macdonald's~\cite[\S2]{SV}, so in the notation of~\cite{Mac}, used in Lemmas~\ref{lem:hook} and~\ref{lem:lower}, these are $P_\lambda(\,\cdot\,;t^{-1},q^{-1})$. For example, at $r=s=1$, $q=2$, $t=3$, the map $\Phi$ annihilates Macdonald's $P_{22}(\,\cdot\,;1/3,1/2)$ but not $P_{22}(\,\cdot\,;1/3,2)$. Their Theorem~5.8 identifies $A$ with the shifted-diagonal algebra $K$ of Section~\ref{sec:shift} under the same hypothesis. As printed, Etingof--Rains Proposition~3.5(i) assumes instead $q^i\ne t^j$ for all $i,j>0$. At $r=s=1$, $qt=1$, this condition holds, yet $A=\C[P_1,P_2]$ by the example after Theorem~\ref{thm}, so $\dim A_3=2$, while Lemma~\ref{lem:K} gives $\dim K_3=3$. In these coordinates the exclusion in Sergeev and Veselov's theorem concerns the inverse equalities. Theorem~\ref{thm} and Lemmas~\ref{lem:K}--\ref{lem:hook} show that $A=K$ exactly when none is bounded.

Yangcheng Li identifies the power sums of a multiplicative string in a sparse polynomial profile with our $P_j$ for $(r,s)=(\ell,1)$, $q=\theta^{-(D-1)}$, $t=\theta$, $D\ge3$~\cite[App.~B.1]{Li}. For $\ell\le D$, the saturated specialization of Li's flat graded lattice at a primitive $D$th root of unity has series $h_{\ell,1}$~\cite[\S6.6, (6.24)--(6.25), Prop.~6.9]{Li}. For $\ell=D+1$, Li's Theorem~6.11 and Appendix~B.2 give a free decomposition of the integral image over parameters of weights $1,\ldots,D+1$ and $2D$, with numerator $1+\sum_{j=D+2}^{3D+1}u^j-u^{2D}$~\cite{Li}. Canceling $1-u^{2D}$ gives $(1-u+u^{D+2})/((1-u)(u;u)_{D+1})=h_{D+1,1}$ (Appendix~\ref{app:euler}). In both cases each graded component has the same dimension in the generic fiber, and we infer the series at the generic point of this curve. In both cases Li also identifies the integral image with the kernel of a difference operator~\cite[Prop.~6.9, App.~B.2]{Li}, which gives the equality of image and kernel on the generic fibre, and for $\ell=D+1$ the free decomposition gives Cohen--Macaulayness there. Theorem~\ref{thm} and Lemma~\ref{lem:hook} give both at every parameter of infinite order on this curve. Over $\C(\theta)$, Li also identifies the kernel and image of restriction to the strings with the symmetric part of Kasatani's Laurent multi-wheel ideal (Section~\ref{sec:strings}), the Laurent polynomials vanishing on the points with disjoint wheels~\cite[Def.~6.1]{Kas}, and with the algebra of the $P_j$~\cite[App.~B.1, p.~41]{Li}. After exchanging the lists this is~\eqref{eq:symquot} for $r=1$, with Li's $\ell,D$ our $s,m+1$. Li's results concern a root-of-unity specialization, and Theorem~\ref{thm:strings} the limit $q\to1$.

Brookner, Corwin, Etingof and Sam proved generic rational freeness and conjectured the exceptional rational parameters~\cite[Thm.~4.4, Conj.~4.8]{BCES}. Their sums $a\,p_j(X)+p_j(Y)$ are the limit $q=t^{-a}$, $t\to1$, of ours~\cite[\S1]{ER}, and $q^mt^n=1$ becomes $a=n/m$. They proved non-Cohen--Macaulayness at $a=b/c$ for coprime integers $b>c\ge1$ with $3\le b\le s$ and $c\le r$, and at $a=c/b$ after exchanging $r$ and $s$~\cite[Prop.~4.7]{BCES}, and noted Cohen--Macaulayness at $a=1,2,1/2$~\cite[Rem.~4.9]{BCES}, which at $a=2$ is Etingof, Gorsky and Losev's theorem~\cite[Prop.~3.11]{EGL}. These are the rational analogues of the non-Cohen--Macaulay assertion of Theorem~\ref{thm:cm}(ii) for coprime $(m,n)$ and, at $a=2$, of Theorem~\ref{thm:wheelcm}(iii).

In Enomoto's notation our curve $q^mt=1$ is the case $(\ell,r)=(m,1)$, and Enomoto's theorem requires $\ell\ne2$. For $m\ge3$ it says that the polynomial representation of the double affine Hecke algebra on $\C[x^{\pm1}]$ has $\lfloor N/m\rfloor+1$ composition factors~\cite[\S4.5, Cor.~6.4]{En}, as Kasatani conjectured~\cite[Conj.~6.4]{Kas}. The ideals $J^{(k)}_q\C[x^{\pm1}]$ of Appendix~\ref{app:wheels}, for $0\le k\le\lfloor N/m\rfloor$, are submodules by Lemma~\ref{lem:stable}, and they increase strictly: a product of one defining linear form for each subspace of $k+1$ tuples, chosen not to vanish on a fixed subspace of $k$ tuples, lies in $J^{(k+1)}$ but not in $J^{(k)}$. With $\C[x^{\pm1}]$ this chain has $\lfloor N/m\rfloor+1$ steps, so $J_q\C[x^{\pm1}]$ has length $s$. The same product, taken over $\mathcal O$, shows that the images of the generic Laurent ideals also form a strictly increasing chain inside $J_q\C[x^{\pm1}]$. So $L_q\C[x^{\pm1}]=J_q\C[x^{\pm1}]$, the Laurent form of Lemma~\ref{lem:flat}, and $J_q/L_q$ is annihilated by a power of $x_1\cdots x_N$. This does not give the polynomial statement, which the Hilbert series of $A$ needs.

Sergeev and Veselov factor the sums through $N=r+ms$ variables when $q^mt=1$~\cite[remark after Cor.~5.7]{SV}. With $s=1$ and $r\ge m\ge2$, the basis of Feigin, Jimbo, Miwa and Mukhin for polynomials vanishing on one geometric progression implies a unique first relation in degree $N+1$ at the generic point~\cite[(2.10)--(2.11), Thm.~2.4]{FJMM}. For $s=m=2$, $r\ge2$, the basis for two such pairs of Kasatani, Miwa, Sergeev and Veselov gives the same conclusion~\cite[Thms.~2.2, 5.2, 7.1]{KMSV}. The rest of this appendix translates both finite-variable results. Kasatani treats related wheel submodules~\cite[Thm.~3.11]{Kas}. Halln\"as, Langmann, Noumi and Rosengren prove kernel identities for the deformed operators~\cite[Thm.~2.1]{HLNR}. For rational sums, Sergeev and Veselov conjectured generic freeness~\cite[\S4]{SVcm} and determined the Jack kernel~\cite[Thm.~2]{SVjack}. For equal strings, Enomoto writes: ``We determine the composition factors of the polynomial representation of DAHA, conjectured by M.~Kasatani''~\cite[Abstract]{En}, and Griffeth observes that ``knowledge of the equivariant graded Betti numbers (in the sense of commutative algebra) of any irreducible representation in category $\mathcal O$ is equivalent to knowledge of the Kazhdan-Lusztig character of the irreducible object''~\cite[Abstract, Thm.~1.4]{Gr}. Proposition~\ref{prop:jantzen} instead reads each coefficient of $\Hilb A^{\rm rat}$ from a Gram matrix. In Etingof and Stoica's Remark~5.11, quoted in Section~1, Theorem~5.14 of the linked version concerns the unitarity of the smallest submodule $N_{1/m}$, and the chain of ideals $I_c^j$ is in Theorem~5.10, just before the remark, which appears to be the intended reference.

Suppose $q^mt=1$. Sergeev and Veselov's remark after Corollary~5.7~\cite{SV} factors the power-sum map through symmetric polynomials in $N=r+ms$ variables, followed by evaluation on $r$ free entries and $s$ geometric strings of length $m$. The coordinate change described above and the rescaled alphabet of Section~\ref{sec:reversal} multiply each free variable or string parameter by a unit. In the first map, from $\Lambda$ to $N$ variables, the first relation is $e_{N+1}$ and it is unique in its degree. To transfer that conclusion through the second map, it suffices that its finite-variable kernel vanish through degree $N+1$.

For $s=1$, $r\ge m\ge2$, take the parameters $k=m-1$ and $r_{\rm F}=2$ of Feigin, Jimbo, Miwa and Mukhin~\cite[(2.10)--(2.11), Thm.~2.4]{FJMM}. Their vanishing condition is evaluation on one length-$m$ string. At the generic point the kernel has a basis indexed by partitions with $\lambda_i-\lambda_{i+k}\ge2$ for $i\le N-k$. Each such partition has size at least $2(N-k)=2(N-m+1)\ge N+2$, since $N=r+m\ge2m$.

For $s=m=2$, $r\ge2$, evaluation uses two pairs $(y,qy)$ in $N=r+4\ge6$ variables. Kasatani, Miwa, Sergeev and Veselov give a graded partition basis for this Macdonald ideal and its Jack limit~\cite[Thms.~2.2, 5.2]{KMSV}. The least degree is $(N-1)(N-3)>N+1$~\cite[Thm.~7.1 and the paragraph following]{KMSV}. In both cases the earlier bases thus imply the unique first relation of degree $N+1$ for the power sums at a generic point of the curve. Exchanging the two lists gives the transposed cases.

\section{Proof of Lemma~\ref{lem:codimone}}\label{app:codimone}
Near a general point of a divisor the entries split into classes, each fed by at most two coordinates, whose numbers of $X$- and $Y$-coordinates are the same over the whole fiber unless $(m,n)$ is $(1,2)$ or $(2,1)$. Then the completions of $A$ and $K$ at that point split over the classes, and Lemma~\ref{lem:hook} gives $A=K$ in ranks at most two.

Call $\{u,tu,\ldots,t^{n-1}u\}$ an $x$-string and $\{t^nv,t^nqv,\ldots,t^nq^{m-1}v\}$ a $y$-string. Each string determines its parameter $u$ or $v$, because $q$ and $t$ have infinite order. Thus the points of a fiber of $\mu$ correspond to the ways of writing the tuple as a union of $r$ $x$-strings and $s$ $y$-strings. Let $\Gamma=\{q^at^b\}\subset\C^\times$. The nonzero entries fall into $\Gamma$-cosets, which we call classes, and the zero entries form one more class. Every string lies in a single class.

\begin{lemma}\label{lem:rigid}
Suppose $(m,n)\notin\{(1,1),(1,2),(2,1)\}$. Let $(X,Y)$ be a point at which at most one of the following occurs: a coordinate vanishes, or two coordinates have their ratio in $\Gamma$. Then every decomposition of $\mu(X,Y)$ into $r$ $x$-strings and $s$ $y$-strings has, in each class, as many $x$-strings and as many $y$-strings as the decomposition given by $(X,Y)$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:rigid}]
Two strings from $(X,Y)$ share a class exactly when the ratio of their coordinates lies in $\Gamma$. Hence all classes contain a single string except at most one, which contains two strings or is the zero class with one string. Call that class, when present, exceptional. Every other class is a nonzero class with a single string. Consider such a class, containing one $x$-string $\{t^iu\}$ with $u\ne0$, and a decomposition of it. Any two of its entries have ratio $t^j$ with $0<|j|<n$. If $m\ge2$, a $y$-string inside it would give $q=t^j$, so $(1,-j)$ would be a multiple of $(m,n)$, which is impossible; hence the only decomposition is the string itself. If $m=1$, a $y$-string is a single entry, and the class is either one $x$-string or $n$ $y$-strings. The same holds for $y$-strings with the roles of $(x,n)$ and $(y,m)$ exchanged.

Write $\delta=(\Delta r,\Delta s)$ for the change of the two counts in a class. The changes sum to zero. If $m,n\ge2$, every nonexceptional class has $\delta=0$, hence so does the exceptional class, whose $\delta$ is determined by the total counts. If $m=1$, then $n\ge3$ by hypothesis. In nonexceptional classes single $y$-strings are rigid and single $x$-strings have $\delta\in\{0,(-1,n)\}$. The exceptional class must then have $\delta=(k,-kn)$ with $k\ge0$; without one, $k=0$ at once. It contains at most two $y$-strings, so $kn\le2$ and $k=0$. Then no $x$-string changes either. The case $n=1$ is symmetric.
\end{proof}

At $(m,n)=(1,2)$ the lemma fails: any $x$-string $\{u,tu\}$ is also two $y$-strings, and two $y$-strings whose coordinates have ratio $t$ form an $x$-string. These two trades cancel along a divisor. The case $(2,1)$ is symmetric.

\begin{proof}[Proof of Lemma~\ref{lem:codimone}]
Write $V=\C^r/\Sym_r\times\C^s/\Sym_s$, let $T=\C[e_1,\ldots,e_N]$ be the coordinate ring of $\C^N/\Sym_N$, and let $W=\operatorname{Spec}A$ be the image of $\mu$, so that $A=T/I$ with $I=\ker(T\to R)$. The support of $K/A$ is closed, so it suffices to find, on each prime divisor $D\subset W$, a point outside the support.

On the labeled space $\C^r\times\C^s$ consider the hyperplanes $u=0$ and $u=\gamma v$, where $u,v$ are distinct coordinates and $\gamma\in\Gamma$, each hyperplane counted once. Two distinct ones meet in codimension two. The map from $\C^r\times\C^s$ to $W$ is finite, so the image of each such intersection has dimension at most $r+s-2<\dim D$. So each of these countably many images meets $D$ in a proper closed subset of $D$, and since $\C$ is uncountable these intersections do not cover $D$. Choose a closed point $z\in D$ outside all of them. Then every point of $\mu^{-1}(z)$, in any labeling, lies on at most one of the hyperplanes, even when entries of $z$ repeat. So every point of $\mu^{-1}(z)$ satisfies the hypothesis of Lemma~\ref{lem:rigid}.

Let $C_1,\ldots,C_e$ be the classes of $z$. By Lemma~\ref{lem:rigid} every point of $\mu^{-1}(z)$ has the same numbers $r_i$ of $x$-strings and $s_i$ of $y$-strings in $C_i$. Write $z_i$ for the part of $z$ in $C_i$, and $T_i,A_i,K_i,R_i,\mu_i$ for the objects of ranks $(r_i,s_i)$ with the same $q,t$. Put $T'=\bigotimes_iT_i$ and similarly $A'$, $K'$, $R'$. The monic polynomial whose roots are the entries factors at $z$ into one factor for each class. These factors are pairwise coprime because different classes share no entry, even when entries repeat within a class. By Hensel's lemma the factorization lifts uniquely to the completion $\widehat T_z$, and the coefficients of the lifted factors identify $\widehat T_z$ with the completion of $T'$ at $(z_i)$. At each $v\in\mu^{-1}(z)$, factoring the two polynomials with roots $X$ and $Y$ by classes identifies $\widehat R_v$ with the completion of $R'$ at $(v_i)$, where $v_i\in\mu_i^{-1}(z_i)$ is the part of $v$ in $C_i$. In these coordinates $\mu$ is the product of the $\mu_i$, since each class factor of the output is the product of the strings in that class. By Lemma~\ref{lem:rigid}, $v\mapsto(v_i)$ is a bijection from $\mu^{-1}(z)$ onto $\prod_i\mu_i^{-1}(z_i)$: each tuple is the class decomposition of exactly one point.

Since $R$ is finite over $T$ and completion is flat, $\widehat I_z$ is the kernel of $\widehat T_z\to R\otimes_T\widehat T_z=\prod_{v\in\mu^{-1}(z)}\widehat R_v$. By the identifications above, this is the completion at $(z_i)$ of $T'\to R'$, because $R'$ is finite over $T'$ and its maximal ideals over $(z_i)$ are the tuples $(v_i)$. Over the field $\C$, tensor products of injections are injective, so $T'\to R'$ has the same kernel as $T'\to A'$, which is $\sum_iI_i\otimes\bigotimes_{j\ne i}T_j$ with $I_i=\ker(T_i\to R_i)$. Completion is exact on finite $T'$-modules, so $\widehat A_z$ is the completion of $A'$ at $(z_i)$.

For $K$, let $B=\C[X',Y',w]^{\Sym_{r-1}\times\Sym_{s-1}}$, and let $\varepsilon_1,\varepsilon_2:R\to B$ evaluate at $(X',w;Y',w)$ and $(X',tw;Y',qw)$, so that $K=\ker(\varepsilon_1-\varepsilon_2)$. The two evaluations agree on $A$ (Section~\ref{sec:shift}), so $\varepsilon_1-\varepsilon_2$ is $A$-linear. Via $\varepsilon_1$, $B$ is finite over $R$: the mark $w$ is a root of the monic polynomial with roots $(X',w)$, and dividing by its linear factor recovers the elementary symmetric functions of $X'$, and similarly for $Y'$. By flatness, $\widehat K_z=K\otimes_A\widehat A_z$ is the kernel of the induced map from $R\otimes_A\widehat A_z$ to $B\otimes_A\widehat A_z$, which is the product of the completions of $B$ at its points $b$ over $z$. At such a point, $\varepsilon_1(b)$ and $\varepsilon_2(b)$ lie in $\mu^{-1}(z)$. Their marked $x$- and $y$-strings lie in one class, which therefore contains both colors. By Lemma~\ref{lem:rigid} and its proof, there is at most one such class $C_{i_0}$, and $(r_{i_0},s_{i_0})=(1,1)$. The coordinates outside the marked pair are the same in both evaluations. So the marked points over $z$ correspond to the tuples formed by a marked point of rank $(1,1)$ over $z_{i_0}$ and points of $\mu_i^{-1}(z_i)$ for $i\ne i_0$. In class coordinates, $\varepsilon_1-\varepsilon_2$ is the difference map of $C_{i_0}$ tensored with the identity of the other $R_i$. If no class contains both colors, the set of marked points over $z$ is empty, and then $B\otimes_A\widehat A_z=0$, as is the completion of the corresponding class term. In both cases exactness over $\C$, followed by completion of finite modules, shows that $\widehat K_z$ is the completion of $K'$ at $(z_i)$, compatibly with $A\subseteq K\subseteq R$. Li uses whole-fiber Hensel factorizations and completed tensor products in a similar way for cyclic root groups~\cite[proof of Thm.~5.6]{Li}.

Each class has $(r_i,s_i)$ equal to $(1,0)$, $(0,1)$, $(2,0)$, $(0,2)$ or $(1,1)$. In the first four cases $A_i$ is a ring of symmetric polynomials in one list, so $A_i=R_i=K_i$. In the last case Lemma~\ref{lem:hook} gives $A_i=K_i$, because $qt\ne1$. Hence $\widehat{A}_z=\widehat{K}_z$, so $(K/A)\otimes_A\widehat A_z=0$. Since $\widehat A_z$ is faithfully flat over $A_z$, $z$ lies outside the support of $K/A$.
\end{proof}

\section{Proofs of Lemmas~\ref{lem:stable}, \ref{lem:limit} and~\ref{lem:limitideal}, and the coefficients}\label{app:strings}

We order each string by increasing index, as in Kasatani's Definition~3.1 and introduction~\cite{Kas}; Definition~6.1 of~\cite{Kas} prints the reverse inequality $i_{l,a+1}<i_{l,a}$. For nonsymmetric ideals the order matters: for one string of length two on three coordinates, the two orders give the ideals generated by $\prod_{i<j}(x_j-qx_i)$ and by $\prod_{i<j}(x_i-qx_j)$.

\begin{proof}[Proof of Lemma~\ref{lem:stable}]
Write
\[
 (\mathcal T_if)(z)=\frac{qz_i-z_{i+1}}{z_i-z_{i+1}}f(s_iz)-\frac{(q-1)z_{i+1}}{z_i-z_{i+1}}f(z).
\]
Let $f\in J_q$ and let $z$ be a point of one of the subspaces with $z_i\ne z_{i+1}$. If $i$ and $i+1$ are consecutive entries of one index tuple, then $z_{i+1}=qz_i$ and the first coefficient vanishes. Otherwise exchanging $i$ and $i+1$ keeps every tuple increasing, so $s_iz\in Z_q$. Either way $(\mathcal T_if)(z)=0$, and by density $\mathcal T_if\in J_q$; also $\mathcal T_i^{-1}=q^{-1}(\mathcal T_i-q+1)$. The map $z\mapsto(tz_N,z_1,\ldots,z_{N-1})$ sends $Z_q$ into itself: a tuple ending at $N$, with $z_N=q^{m-1}z_{i_1}$, becomes the tuple $1<i_1+1<\cdots<i_{m-1}+1$ with first entry $tz_N=q^{-1}z_{i_1}$. So $\omega f\in J_q$. As $\omega$ is bijective on each $F[x]_d$, also $\omega^{-1}J_q=J_q$.

At $x_i=0$ the second term of $U_i$ vanishes, so $(U_ig)|_{x_i=0}=(s_ig)|_{x_i=0}$. By induction
\[
 (U_1\cdots U_{N-1}f)(0,y_1,\ldots,y_{N-1})=f(y_1,\ldots,y_{N-1},0).
\]
 Hence $(Of)|_{x_N=0}=f|_{x_N=0}$, and $x_N$ divides $(O-1)f$. If $f\in J_q$, then $(O-1)f\in J_q$. No subspace lies in $x_N=0$, so the quotient vanishes on $Z_q$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:limit}]
Let $\omega_0f(x)=f(x_N,x_1,\ldots,x_{N-1})$. Modulo $h^2$, $t\equiv1-mh$ and $\omega\equiv\omega_0(1-mh\,x_1\partial_1)$, and $U_i=s_i+hE_i$ with $E_i=x_i(s_i-1)/(x_i-x_{i+1})$. Using $\omega_0s_1\cdots s_{N-1}=1$ and $\omega_0x_1\partial_1=x_N\partial_N\omega_0$, the coefficient of $h$ in $O$ is
\[
 -m\,x_N\partial_N+\sum_{k<N}\tau_k^{-1}(E_ks_k)\tau_k,\qquad \tau_k=s_k s_{k+1}\cdots s_{N-1}.
\]
Here $E_ks_k=x_k(1-s_k)/(x_k-x_{k+1})$, and conjugation by $\tau_k$ moves the indices $k,k+1$ to $N,k$. So the sum is $x_N\sum_{k<N}(1-s_{kN})/(x_N-x_k)$, and the coefficient is $-m\,x_ND_N$.
\end{proof}

For the coefficients, let $\beta_c$ be the contravariant form on $M_c(\C)=\C[x]$, normalized by $\beta_c(1,1)=1$ and $\beta_c(x_if,g)=\beta_c(f,D_ig)$~\cite[Prop.~2.2]{ES}. Let $G_d(c)$ be its matrix on a basis of $\Lambda^N_d$, with entries polynomial in $c$.

\begin{proposition}\label{prop:jantzen}
Put $a=\lfloor N/m\rfloor-s+1$. Then $\dim A^{\rm rat}_d$ is the number of partitions of $d$ with at most $N$ parts, minus the number of elementary divisors of $G_d(1/m+\varepsilon)$ over $\C[[\varepsilon]]$ that are divisible by $\varepsilon^a$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:jantzen}]
Let $\mathcal J^k$ consist of the $f\in\C[x]$ with a lift $\tilde f$ over $\C[[\varepsilon]]$ such that $\beta_{1/m+\varepsilon}(\tilde f,g)\in\varepsilon^k\C[[\varepsilon]]$ for all $g\in\C[x]$. Put $l=\lfloor N/m\rfloor$. Etingof and Stoica write that ``the Jantzen filtration on $M_c(\C)$ coincides with the filtration by the ideals $I_c^j$''~\cite[\S5.2]{ES}, and their footnote there credits earlier discussion of this fact to Cherednik~\cite{Ch}. Their Theorem~5.10(v), ``the forms $\beta$ and $\gamma$ have a zero of order exactly $l-j+1$ on the ideal $I_c^j$'', fixes the indexing $\mathcal J^{l-j+1}=I_c^j$, so $\mathcal J^a=J_1$. The form is $\Sym_N$-invariant, so a symmetric $f$ has a symmetric lift and only symmetric $g$ matter. Thus $\mathcal J^k\cap\Lambda^N$ is the Jantzen filtration of $G_d$. Its dimension in degree $d$ is the number of elementary divisors divisible by $\varepsilon^k$. Now apply~\eqref{eq:symquot}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:limitideal}]
Each quotient $\mathfrak o[x]_d/(J_{\mathfrak o})_d$ is torsion-free, hence free, so $J_{\mathfrak o}$ specializes injectively in each degree and $\dim L_d=\dim_{\mathfrak K}(J_{1+h})_d$. For each subspace $V$ in $Z_{1+h}$, let $P_V\subseteq \mathfrak o[x]$ be generated by its linear equations. Then $\mathfrak o[x]/P_V$ is a polynomial ring over $\mathfrak o$, so $P_V$ is the set of elements of $\mathfrak o[x]$ vanishing on $V$. Hence $J_{\mathfrak o}\subseteq P_V$, and $L$ lies in the ideal of the subspace $V_0$ given by the equations of $P_V$ at $h=0$. So $L\subseteq J_1$. Also $J_{\mathfrak o}$ contains $\prod_VP_V$, so $L$ vanishes only on $\bigcup_VV_0=X_m^s$. Thus the zero set of $L$ is $X_m^s$.

By Lemma~\ref{lem:stable}, $J_{\mathfrak o}$ is stable under $\mathcal T_i$, which is $s_i$ at $h=0$, and under $(O-1)/x_N$. The image of $(O-1)f$ is divisible by $h$ since $O=1$ at $h=0$. As $h$ and $x_N$ are coprime primes of the factorial ring $\mathfrak o[x]$, the element $(O-1)f/(hx_N)$ lies in $\mathfrak o[x]$, and in $J_{1+h}$ since $h$ is a unit of $\mathfrak K$. By Lemma~\ref{lem:limit} it specializes to $-mD_N\bar f$. So $L$ is stable under $\Sym_N$ and every Dunkl operator, and it is a submodule of the polynomial representation $M_{1/m}(\C)$. By Etingof and Stoica's Lemma~5.13, ``Any submodule $E$ of $M_c(\C)$ coincides with $I_c^j$ for some $j$''. By their Theorem~5.10(iii)--(iv) at $c=1/m$, $I_c^j$ is the radical ideal of $X_m^j$~\cite{ES}. These varieties have different dimensions, so $L=I_c^s=J_1$.
\end{proof}

\section{Proofs of Lemma~\ref{lem:flat} and Theorem~\ref{thm:wheelcm}(i), (ii)}\label{app:wheels}

Appendix~\ref{app:pointwise} gives an independent, partly computer-assisted proof of Lemma~\ref{lem:flat} for $(r,s,m)=(3,2,3)$. Throughout, $m\ge2$, $t=q^{-m}$ and $N=r+ms$ with $r\ge0$; $q\in\C^\times$ has infinite order unless it is the indeterminate $u$. For a set $W$ of indices and $k\ge0$, let $J^{(k)}_q(W)$ be the ideal of the union of the subspaces of $\C^W$ on which $k$ disjoint increasing tuples $i_1<\cdots<i_m$ in $W$ satisfy $x_{i_{a+1}}=qx_{i_a}$. It is $0$ for $k=0$ and the unit ideal if $km>|W|$, $J^{(k)}_q(W)\subseteq J^{(k+1)}_q(W)$, and $J_q=J^{(s)}_q(\{1,\ldots,N\})$. Lemma~\ref{lem:stable} applies to every $J^{(k)}_q$. Write $p_k=\sum_ix_i^k$ and $\Delta=(O-1)/x_N$.

\paragraph{Descent.} Each $\mathcal T_i$, hence each $U_i$, commutes with multiplication by symmetric polynomials, and $\omega(p_kf)=(p_k+(t^k-1)x_N^k)\,\omega f$. Hence $O(p_kf)=(p_k+(t^k-1)x_N^k)\,Of$ and
\begin{equation}\label{eq:comm}
\Delta(p_kf)-p_k\Delta f=(t^k-1)x_N^{k-1}Of .
\end{equation}

\begin{lemma}\label{lem:descent}
Let $M$ be a $\C[x]$-module with $\C$-linear maps $\omega,O,\Delta:M\to M$, with $\omega$ and $O$ bijective, such that $\omega x_{j+1}=x_j\omega$ for $j<N$ and~\eqref{eq:comm} holds on $M$ for all $k\ge1$. If $p_kM=0$ for some $k\ge1$, then $M=0$.
\end{lemma}
\begin{proof}
If $p_kM=0$, then~\eqref{eq:comm} gives $(t^k-1)x_N^{k-1}OM=\Delta p_kM-p_k\Delta M=0$. As $t^k\ne1$ and $OM=M$, $x_N^{k-1}M=0$; for $k=1$ this is $M=0$. For $k\ge2$, if $x_{j+1}^{k-1}M=0$ then $x_j^{k-1}M=x_j^{k-1}\omega M=\omega x_{j+1}^{k-1}M=0$. So $p_{k-1}M=0$, and we descend to $k=1$.
\end{proof}

\paragraph{Splitting.} Let $R_0$ be a field or a discrete valuation ring and let $S$ and $T$ be graded polynomial rings over $R_0$ in disjoint sets of variables. Call a homogeneous ideal split if the quotient by it is free over $R_0$ in each degree. We write $P+Q$ for $PT+SQ$ in $S\otimes_{R_0}T$.

\begin{lemma}\label{lem:split}
\begin{enumerate}
\item[(i)] For finite families of split ideals $P_\alpha\subseteq S$ and $Q_\beta\subseteq T$, the ideals $P=\bigcap_\alpha P_\alpha$ and $Q=\bigcap_\beta Q_\beta$ are split, and $\bigcap_{\alpha,\beta}(P_\alpha+Q_\beta)=P+Q$.
\item[(ii)] Let $A_0\subseteq\cdots\subseteq A_s$ in $S$ and $B_0\subseteq\cdots\subseteq B_s$ in $T$ be split, and $K=\bigcap_{k=0}^s(A_k+B_{s-k})$. In each pair of degrees there are decompositions $S_d=\bigoplus_{i=0}^{s+1}E_i$ and $T_e=\bigoplus_{j=0}^{s+1}F_j$ with $(A_k)_d=\bigoplus_{i\le k}E_i$ and $(B_l)_e=\bigoplus_{j\le l}F_j$. Then $(A_k+B_l)_{d,e}$ is the sum of the $E_i\otimes F_j$ with $i\le k$ or $j\le l$, and $K_{d,e}$ is the sum of those with $i+j\le s+1$.
\item[(iii)] If $R_0$ is a discrete valuation ring, the image of $K$ over the residue field is $\bigcap_k(\bar A_k+\bar B_{s-k})$, where bars denote images.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Each $S/P$ embeds in $\bigoplus_\alpha S/P_\alpha$, so its graded pieces are finitely generated and torsion-free, hence free; likewise for $T/Q$. The map $S/P\otimes T/Q\to\bigoplus_\alpha S/P_\alpha\otimes T/Q\to\bigoplus_{\alpha,\beta}S/P_\alpha\otimes T/Q_\beta$ is injective, the first step because $T/Q$ is flat and the second because $\bigoplus_\alpha S/P_\alpha$ is free. Its kernel on $S\otimes T$ is therefore $P+Q$, and it is also $\bigcap_{\alpha,\beta}(P_\alpha+Q_\beta)$.
(ii) Each $(A_k)_d/(A_{k-1})_d$ lies in the free module $S_d/(A_{k-1})_d$, so it is free and $(A_{k-1})_d$ is a direct summand of $(A_k)_d$, and $(A_s)_d$ of $S_d$; this gives the $E_i$, and similarly the $F_j$. Sums of blocks $E_i\otimes F_j$ intersect blockwise. A block with $i\ge1$ lies in every $A_k+B_{s-k}$ exactly when $j\le s-k$ for all $k<i$, that is when $i+j\le s+1$; a block with $i=0$ lies in all of them.
(iii) The images of the $E_i$ and $F_j$ are decompositions of the same kind for the $\bar A_k$ and $\bar B_l$, so by (ii) over the residue field both sides are the sum of the images of the blocks with $i+j\le s+1$.
\end{proof}

\paragraph{Local models.} Let $q$ have infinite order and let $z\in\C^N$ be nonzero. Put $Z=\{i:z_i=0\}$ and let $U$ be its complement. For $i\in U$ write $z_i=q^{w_i}c_i$, where $c_i$ is a chosen representative of the coset $z_iq^{\mathbb Z}$; the integer level $w_i$ is unique. Call $i<j$ in $U$ an edge if $c_i=c_j$ and $w_j=w_i+1$, and call a collection of disjoint increasing $m$-tuples in $U$ allowed if consecutive entries of each tuple form edges. Let $B_l\subseteq\C[y_U]$ be the intersection, over the allowed collections of $l$ tuples, of the ideals generated by $y_j-y_i$ for their edges (the unit ideal if there is none). Then $B_0=0$ and $B_l\subseteq B_{l+1}$. Over $R_0=\C$ or $R_0=\mathcal O$, the local ring of $\C[u]$ at $u=q$, let $\psi:R_0[x]\to R_0[y]$ be the isomorphism with $\psi(x_i)=u^{w_i}y_i$ for $i\in U$ and $\psi(x_i)=y_i$ for $i\in Z$, where $u=q$ if $R_0=\C$. It corresponds to the point $y^0$ with $y^0_i=c_i$ for $i\in U$ and $y^0_i=0$ for $i\in Z$.

\begin{lemma}\label{lem:localmodel}
For each $k$, the ideal $\psi\bigl(J^{(k)}_q\bigr)$ agrees near $y^0$ with $\bigcap_{h=0}^k\bigl(J^{(h)}_q(Z)+B_{k-h}\bigr)$, and $\psi\bigl(J^{(k)}_u\cap\mathcal O[x]\bigr)$ agrees near $(q,y^0)$ with $\bigcap_h\bigl(J^{(h)}_{\mathcal O}(Z)+B_{k-h}\bigr)$, where $J^{(h)}_{\mathcal O}(Z)=J^{(h)}_u(Z)\cap\mathcal O[y_Z]$.
\end{lemma}
\begin{proof}
If $z$ satisfies the equations of a tuple, then its coordinates in that tuple all vanish or are all nonzero, since $q\ne0$. Since $q$ has infinite order, a tuple in $U$ satisfies the equations at $z$ exactly when it is allowed. Over $\mathcal O$, $J^{(k)}_u\cap\mathcal O[x]$ is the intersection of the ideals $P_C$ generated by $x_{i_{a+1}}-ux_{i_a}$ over the tuples of a collection $C$, because each $\mathcal O[x]/P_C$ is a polynomial ring over $\mathcal O$. If the subspace of $C$ at $u=q$ misses $z$, one of these generators is a unit near $(q,z)$. The remaining $C$ consist of $h$ tuples in $Z$ and an allowed collection of $k-h$ tuples in $U$, and $\psi$ carries $x_j-ux_i$ to $u^{w_j}(y_j-y_i)$ on each edge. Intersections commute with localization, and Lemma~\ref{lem:split}(i), with $S=R_0[y_Z]$ and $T=R_0[y_U]$, collects the remaining terms with $h$ tuples in $Z$. The case $R_0=\C$ is the same.
\end{proof}

\begin{lemma}\label{lem:flat}
Let $q\in\C^\times$ have infinite order and let $L_q\subseteq\C[x]$ be the image at $u=q$ of $J_u\cap\mathcal O[x]$. Then $L_q=J_q$.
\end{lemma}
\begin{proof}
We prove $L^{(k)}_q=J^{(k)}_q$ for all $k$, by induction on $N$, where $L^{(k)}_q$ is the image of $J^{(k)}_{\mathcal O}=J^{(k)}_u\cap\mathcal O[x]$. As in Lemma~\ref{lem:limitideal}, $L^{(k)}_q\subseteq J^{(k)}_q$, the two have the same zero set, and $J^{(k)}_{\mathcal O}$ is split. Let $z\ne0$. If $z$ is off the zero set, both ideals are the unit ideal near $z$. Otherwise use Lemma~\ref{lem:localmodel}. Since $|Z|<N$, the induction hypothesis says that the image of $J^{(h)}_{\mathcal O}(Z)$ is $J^{(h)}_q(Z)$ for every $h$, and $B_l$ is defined over $\C$. By Lemma~\ref{lem:split}(i), all these ideals are split, and Lemma~\ref{lem:split}(iii) shows that the image of $\bigcap_h(J^{(h)}_{\mathcal O}(Z)+B_{k-h})$ is $\bigcap_h(J^{(h)}_q(Z)+B_{k-h})$. Taking images commutes with localization and with $\psi$, so $L^{(k)}_q$ and $J^{(k)}_q$ agree near $z$.

Thus $M=J^{(k)}_q/L^{(k)}_q$ is a finitely generated graded module supported at the origin. It has finite length, so $p_kM=0$ for large $k$. Both ideals are stable under $\mathcal T_i^{\pm1}$, $\omega^{\pm1}$ and $\Delta$, by Lemma~\ref{lem:stable} and, for $L^{(k)}_q$, because these operators have coefficients in $\mathcal O$ and preserve $\mathcal O[x]$. So $\omega$, $O=\omega U_1\cdots U_{N-1}$ and $\Delta$ act on $M$, with $\omega$ and $O$ bijective. Lemma~\ref{lem:descent} gives $M=0$.
\end{proof}

\paragraph{The algebra.} Fix $\mathbf t$ with $\mathbf t^2=q$. Cherednik's double affine Hecke algebra, in the conventions of Braverman, Etingof and Finkelberg~\cite[Def.~3.1]{BEF}, with their parameters $(q,t)$ equal to our $(t,q)$, is generated by invertible $X_i,Y_i,T_i$ with relations (R1)--(R12). Cherednik's polynomial representation $\rho$ on $\C[X^{\pm1}]$~\cite[Prop.~3.3]{BEF} has $\rho(X_i)=x_i$, $\rho(\mathbf tT_i)=\mathcal T_i$, so $\rho(\mathbf tT_i^{-1})=U_i$, and $\rho(Y_1)=U_1\cdots U_{N-1}\omega$ with our $\omega$. Let $\mathbb H$ be its subalgebra generated by the $T_i$, $X_i$, $Y_i^{\pm1}$ and $D_1=X_1^{-1}(Y_1-1)$, Braverman, Etingof and Finkelberg's cyclotomic algebra $\mathcal H^1_N$ with $Z_1=1$~\cite[Def.~3.5, \S3.5]{BEF}, and let $\mathbb H^+$ be the subalgebra generated by the $T_i$, $X_i$ and $D_i$, where $D_{i+1}=T_i^{-1}D_iT_i^{-1}$.

\begin{lemma}\label{lem:bef}
\begin{enumerate}
\item[(i)] $\rho(\mathbb H)$ preserves $\C[x]$, and every $J^{(k)}_q$ is an $\mathbb H$-submodule.
\item[(ii)] $\mathbb H$ is flat as a right module over $P=\C[X_1,\ldots,X_N]$.
\item[(iii)] For every $h\in\mathbb H$ there is $e\in\mathbb Z$ with $(X)^nh\subseteq\mathbb H\,(X)^{n+e}$ for all $n\ge\max(0,-e)$, where $(X)$ is the ideal of $P$ generated by the $X_i$.
\item[(iv)] The element $\hat\omega=\mathbf t^{1-N}T_{N-1}\cdots T_1Y_1$ is invertible in $\mathbb H$ with $\rho(\hat\omega)=\omega$, and $\hat\omega X_{j+1}=X_j\hat\omega$ for $j<N$. The elements $\hat O=\hat\omega Y_1\hat\omega^{-1}$ and $\hat\Delta=t\hat\omega D_1\hat\omega^{-1}$ of $\mathbb H$ satisfy~\eqref{eq:comm} in $\mathbb H$, with $\rho(\hat O)=O$ and $\rho(\hat\Delta)=\Delta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(iv) We use the relations of~\cite[Def.~3.1]{BEF}. (R8) in the form (R8a) there and (R4) give $X_1T_1Y_1=T_1Y_1X_2$, and with (R5), $X_1\hat\omega=\hat\omega X_2$. The braid relations and (R7) give $\hat\omega T_j=T_{j-1}\hat\omega$ for $2\le j<N$, and then (R4) gives $\hat\omega X_{j+1}=X_j\hat\omega$ by induction on $j$. By (R1), (R4) and (R5), $T_i$ commutes with symmetric polynomials in the $X_j$, and (R9) gives $Y_1\tilde X=t\tilde XY_1$ for $\tilde X=X_1\cdots X_N$. So $\hat\omega\tilde X=t\tilde X\hat\omega$ and $\hat\omega X_1=tX_N\hat\omega$. Hence $\hat\omega p_k\hat\omega^{-1}=p_k+(t^k-1)X_N^k$ and, as $\hat O=\mathbf t^{N-1}\hat\omega T_1^{-1}\cdots T_{N-1}^{-1}$, $\hat Op_k=(p_k+(t^k-1)X_N^k)\hat O$. Also $\hat\omega X_1^{-1}\hat\omega^{-1}=t^{-1}X_N^{-1}$, so $\hat\Delta=X_N^{-1}(\hat O-1)$ and~\eqref{eq:comm} follows. The images under $\rho$ follow from $\rho(Y_1)=U_1\cdots U_{N-1}\omega$.

(i) By~\cite[Prop.~3.6]{BEF} with $Z_1=1$, $\rho(\mathbb H)$ preserves $\C[x]$. By (iv), $\rho(D_1)=t^{-1}\omega^{-1}\Delta\omega$, and $\mathbb H$ is generated by $\mathbb H^+$ and $Y_1^{-1}$~\cite[Thm.~3.18(iii)]{BEF}. So it suffices that $J^{(k)}_q$ is stable under $\mathcal T_i^{\pm1}$, $\omega^{\pm1}$ and $\Delta$, which is Lemma~\ref{lem:stable}.

(ii) By~\cite[Thm.~3.18(ii)]{BEF}, the products $X^aT_wD^b$ over $a,b\in\mathbb Z_{\ge0}^N$ and a basis $T_w$ of the finite Hecke algebra form a basis of $\mathbb H^+$, for any values of the parameters. The involution of~\cite[Prop.~3.19]{BEF} exchanges $X_i$ and $D_i$, inverts $T_i$ and the parameters, and preserves $\mathbb H^+$. Applied to this basis at the inverted parameters, it shows that the products $D^bT_wX^a$ also form a basis; this is also the remark after~\cite[Cor.~3.31]{BEF} at level one. Thus $\mathbb H^+$ is free as a right $P$-module. The element $\tilde Y=Y_1\cdots Y_N$ lies in $\mathbb H^+$, since $Y_1=1+X_1D_1$ and $Y_{i+1}=T_iY_iT_i$ (R6). By (R10), $\tilde YX_i=tX_i\tilde Y$; by (R6), (R7) and (R12), $\tilde Y$ commutes with the $T_i$; hence $\tilde YD_1=t^{-1}D_1\tilde Y$ and $\tilde Y\mathbb H^+=\mathbb H^+\tilde Y$. As $Y_1^{-1}=\tilde Y^{-1}Y_2\cdots Y_N$, $\mathbb H=\bigcup_k\tilde Y^{-k}\mathbb H^+$, a directed union of right $P$-submodules isomorphic to $\mathbb H^+$, which is flat.

(iii) Conjugation by $\tilde Y$ multiplies $X_i$ by $t$, $D_i$ by $t^{-1}$ and fixes $T_i$, so the basis element $D^bT_wX^a$ is an eigenvector with eigenvalue $t^{|a|-|b|}$. As $t$ has infinite order, $\mathbb H^+$ is graded by $e=|a|-|b|$, and a monomial of degree $n$ in the $X_i$ times an element of degree $e$ has degree $n+e$, so lies in the span of the $D^bT_wX^a$ with $|a|=n+e+|b|\ge n+e$. For $h=\tilde Y^{-k}h'$, use $X_i\tilde Y^{-k}=t^k\tilde Y^{-k}X_i$.
\end{proof}

\begin{lemma}\label{lem:loccoh}
Let $\Sigma=\C[x,a]$ for further variables $a$, let $\mathfrak M$ be the ideal of $\Sigma$ generated by all variables, and let $M$ be a $\Sigma$-module with an $\mathbb H$-action that commutes with $\C[a]$ and restricts to the action of $\C[x]$. Then every $H^i_{\mathfrak M}(M)$ carries such an action. A module with such an action that is annihilated by a power of $(x_1,\ldots,x_N)$ is zero.
\end{lemma}
This is the analogue of Etingof, Gorsky and Losev's Lemma~3.4~\cite{EGL} for the rational Cherednik algebra. Where their second proof~\cite[\S3.2]{EGL} argues from the supports of such modules, the last statement uses the commutator of Lemma~\ref{lem:descent}.
\begin{proof}
The algebra $\mathbb H'=\mathbb H\otimes\C[a]$ is flat as a right $\Sigma$-module, by Lemma~\ref{lem:bef}(ii). For an injective $\mathbb H'$-module $I$, $\operatorname{Hom}_\Sigma(-,I)=\operatorname{Hom}_{\mathbb H'}(\mathbb H'\otimes_\Sigma-,I)$ is exact, so $I$ is an injective $\Sigma$-module. The $\mathfrak M$-torsion of an $\mathbb H'$-module consists of the elements killed by powers of $(x)$ and of $(a)$, so it is an $\mathbb H'$-submodule by Lemma~\ref{lem:bef}(iii). Applying it to an injective resolution of $M$ by $\mathbb H'$-modules computes $H^i_{\mathfrak M}(M)$ with an $\mathbb H'$-action. If $(x)^c$ annihilates a module with such an action, so does $p_c$, and Lemma~\ref{lem:descent} applies to the actions of $\hat\omega$, $\hat O$ and $\hat\Delta$ by Lemma~\ref{lem:bef}(iv).
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:wheelcm}(i).} We prove more. Let $\Sigma=\C[x_1,\ldots,x_n,a]$, let $C_0,\ldots,C_s\subseteq\C[a]$ be homogeneous ideals, put $I_q=\bigcap_{k=0}^s(J^{(k)}_q+C_k)$ and $M_q=\Sigma/I_q$, with $J^{(k)}_q=J^{(k)}_q(\{1,\ldots,n\})$. We show by induction on $n$ that whether $E_q=\operatorname{Ext}^j_\Sigma(M_q,\Sigma)$ vanishes does not depend on $q$. For $n=N$, there are no variables $a$, $C_s=0$ and $C_k$ is the unit ideal for $k<s$, so $M_q=B_q$, and graded local duality turns this into (i). For $n=0$ nothing depends on $q$.

Let $n\ge1$ and $E_q\ne0$. By Lemma~\ref{lem:bef}(i), $\mathbb H$ acts on $M_q$, commuting with $\C[a]$. If a power of $(x)$ annihilated $E_q$, then by graded local duality the corresponding $H^i_{\mathfrak M}(M_q)$ would be nonzero and annihilated by the same power, contradicting Lemma~\ref{lem:loccoh}. So the support of $E_q$ contains a point $(z,a^0)$ with $z\ne0$. The module is bigraded, so its support is closed under scaling $a$, and contains $(z,0)$.

Apply Lemma~\ref{lem:localmodel} at $z$. Translating $y_U$ by $y^0_U$, which is constant on classes, leaves each $B_l$ unchanged. By Lemma~\ref{lem:split}(i) over $\C$, applied first with the variables $a$ against the others and then with $x_Z$ against $(y_U,a)$,
\[
\bigcap_k\Bigl(\bigcap_h\bigl(J^{(h)}_q(Z)+B_{k-h}\bigr)+C_k\Bigr)=\bigcap_h\bigl(J^{(h)}_q(Z)+C'_h\bigr),\qquad C'_h=\bigcap_k(B_{k-h}+C_k),
\]
with $B_l$ the unit ideal for $l<0$. So $M_q$ at $(z,0)$ has the local ring of $M'_q=\Sigma'/\bigcap_h(J^{(h)}_q(Z)+C'_h)$ at the origin, where $\Sigma'=\C[x_Z,y_U,a]$. This module has the same form, with $|Z|<n$ and the auxiliary ideals $C'_h$, which do not involve $q$. Hence $\operatorname{Ext}^j_{\Sigma'}(M'_q,\Sigma')\ne0$, and by induction $\operatorname{Ext}^j_{\Sigma'}(M'_{q'},\Sigma')\ne0$ for every $q'$ of infinite order. Choose $z'$ with $z'_i=0$ for $i\in Z$ and $z'_i=q'^{w_i}c'_i$ for $i\in U$, with $c'_i$ depending only on the class of $i$ and lying in different cosets of $q'^{\mathbb Z}$ for different classes. Then $z'$ has the same edges, so $M_{q'}$ at $(z',0)$ has the same local model and $E_{q'}\ne0$. By symmetry the claim follows.\qed

\paragraph{Proof of Theorem~\ref{thm:wheelcm}(ii).} Suppose $m=2$ or $s=\lfloor N/m\rfloor$. The set $X_{k,\ell}(n)$ of Etingof, Gorsky and Losev lies in the hyperplane $\sum_ix_i=0$~\cite[Prop.~3.6]{EGL}, and at $(k,\ell,n)=(s,m,N)$, $X_m^s$ is its product with the line of constant vectors. So $\C[x]/J_1=\C[X_m^s]$ is Cohen--Macaulay~\cite[Props.~3.9, 3.11]{EGL}, of dimension $d=r+s$. In Lemma~\ref{lem:limitideal}, $\mathfrak o[x]/J_{\mathfrak o}$ is free over $\mathfrak o$ in each degree, with fibre $\C[x]/J_1$ at $h=0$. Let $\theta_1,\ldots,\theta_d$ be linear forms over $\C$ forming a regular sequence on $\C[x]/J_1$. By the local criterion of flatness~\cite[Thm.~22.5 and its corollary]{Mat}, applied at the ideal $(h,x)$ and then extended to the graded module, they form a regular sequence on $\mathfrak o[x]/J_{\mathfrak o}$, hence on $\mathfrak K[x]/J_{1+h}$. The ideal $J_u$ of a finite union of subspaces defined over $\mathbb Q(u)$ commutes with extension of the field, and Cohen--Macaulayness does not change under it, so $B_q$ is Cohen--Macaulay for transcendental $q$, and by (i) for every $q$ of infinite order.

Now let $m\ge3$ and $s<\lfloor N/m\rfloor$. Choose $z$ with all coordinates nonzero, in which the blocks $\{(c-1)m+1,\ldots,cm\}$, $1\le c\le s+1$, carry strings $z_{(c-1)m+a}=q^{a-1}\gamma_c$, the remaining coordinates are $\gamma_c$ for $c>s+1$, and the $\gamma_c$ lie in different cosets of $q^{\mathbb Z}$. The allowed tuples are the $s+1$ blocks, so by Lemma~\ref{lem:localmodel}, after a linear change of coordinates, $B_q$ near $z$ is the product of a smooth germ with the germ at $0$ of the union of the $s+1$ coordinate subspaces $\Pi_c$ of dimension $m-1$ in $\C^{(s+1)(m-1)}$ that use the coordinates of one block. Their ring $R$ embeds in $\bigoplus_c\C[\Pi_c]$ with cokernel $\C^s$ in degree $0$, since in positive degrees a monomial restricts to a nonzero function on at most one $\Pi_c$. Each $\C[\Pi_c]$ is a polynomial ring in $m-1\ge2$ variables, so $H^1_{\mathfrak m}(R)\cong\C^s\ne0$ while $\dim R=m-1\ge2$. So $B_q$ is not Cohen--Macaulay at $z$, as in~\cite[proof of Prop.~3.11, part (1)]{EGL}.\qed

\section{A first-discrepancy proof for three single entries and two strings of length three}\label{app:pointwise}

This appendix gives a second, partly computer-assisted proof of Lemma~\ref{lem:flat}, and so of Theorem~\ref{thm:strings}, for $(r,s,m)=(3,2,3)$. It does not use Appendix~\ref{app:wheels}. In outline, let $L_q$ be the specialization at $q$ of the ideal over $\C(q)$. It lies in $J_q$ and has the dimensions of $J_1$. In the least degree $d$ where they differ, the quotient carries an irreducible Hecke module $E_\lambda$ on which $O$ is the identity, by Lemma~\ref{lem:stable}. A determinant identity, the triangularity of Cherednik's operators and the degrees of $E_\lambda$ in $\C[x]$ leave six possible pairs $(d,\lambda)$. In five, a joint eigenvector of Cherednik's operators in $J_q$ has a leading monomial whose restriction to some subspace of $Z_q$ meets no other monomial of the vector, so it does not vanish there. In the sixth, $J_q$ would contain two copies of $E_\lambda$, one from $L_q$, while the eigenspace that each copy meets is one-dimensional.

We keep the notation of Section~\ref{sec:strings} and fix $q\in\C^\times$ of infinite order. Let $\mathcal O$ be the local ring of $\C[u]$ at $u=q$, let $J_{\mathcal O}=J_u\cap\mathcal O[x]$ with $J_u\subseteq\C(u)[x]$, and let $L_q\subseteq\C[x]$ be its image at $u=q$. As in Lemma~\ref{lem:limitideal}, $L_q\subseteq J_q$ and $\dim(L_q)_d=\dim_{\C(u)}(J_u)_d$. Both are stable under the $\mathcal T_i$, $\omega$ and $(O-1)/x_N$ at $q$, and $H_N(q)$ is semisimple. Its irreducible modules $E_\lambda$ are indexed by partitions of $N$ as the specializations of the generic ones, and the multiplicity of $E_\lambda$ in a fibre of a free $\mathcal O$-module with $H_N$-action is that of the generic fibre, by Tits's deformation theorem~\cite[\S7.4, Thm.~7.4.6]{GP}, applied to the specialization $u\mapsto q$ of the free $\mathcal O$-module. Write $\mathrm{ct}(\lambda)$ for the sum of the contents of $\lambda$ and $n(\lambda)=\sum_i(i-1)\lambda_i$. For a standard tableau $T$ of shape $\lambda$, let $c_T(k)$ be the content of the box containing $k$. For a composition $\alpha$ of $d$ into $N$ parts, let $\rho_\alpha(i)$ be the position of $i$ when the indices are sorted by decreasing $\alpha_i$, breaking ties by increasing index.

\begin{lemma}\label{lem:discrepancy}
Suppose that $d$ is the least degree with $(L_q)_d\ne(J_q)_d$, and let $E_\lambda$ occur in $W=(J_q)_d/(L_q)_d$. Then $O=1$ on $W$, $md=\binom N2-\mathrm{ct}(\lambda)$, $d\ge n(\lambda)$, and $\lambda$ dominates $(m^s,1^r)$. For each standard tableau $T$ of shape $\lambda$ there is a composition $\alpha$ of $d$ with
\[
 N-\rho_\alpha(i)-m\alpha_i=c_T(N+1-i)\qquad(1\le i\le N).
\]
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:discrepancy}]
For $f\in(J_q)_d$, Lemma~\ref{lem:stable} gives $(O-1)f=x_Ng$ with $g\in(J_q)_{d-1}=(L_q)_{d-1}$, so $(O-1)f\in L_q$ and $O=1$ on $W$. Both ideals are stable under $\omega$ and the $\mathcal T_i$, so on $W$ the operator $\omega=(U_1\cdots U_{N-1})^{-1}$ lies in the image of $H_N(q)$ and preserves a submodule $E\cong E_\lambda$. Since $\omega^N$ multiplies every variable by $t$, $\omega^N=t^d=q^{-md}$ on $W$. The $U_i$ are conjugate in $H_N(q)$, with eigenvalues $1$ and $-q$. Let $b$ be the multiplicity of $-q$ for $U_1$ on $E$, so $\det(\omega|_E)=(-q)^{-(N-1)b}$. Comparing $N$th powers gives $q^{-md\dim E}=q^{-N(N-1)b}$, as $N(N-1)$ is even. Since $q$ has infinite order, $md\dim E=N(N-1)b$. By Tits's deformation theorem, $b$ is the multiplicity of $-1$ for a transposition on the Specht module $S^\lambda$, namely $\frac12\dim S^\lambda\,(1-\mathrm{ct}(\lambda)/\binom N2)$ by Frobenius's formula for the character at a transposition. This gives $md=\binom N2-\mathrm{ct}(\lambda)$.

The multiplicities of $E_\lambda$ in $\C[x]_d$ and in $\C[x]_d/(L_q)_d$ are those of the generic fibres, hence of $S^\lambda$ in $\C[x]_d$ and, by Lemma~\ref{lem:limitideal} over $\C[[h]]$, in $\C[x]_d/(J_1)_d=\C[X_m^s]_d$. The graded multiplicity of $S^\lambda$ in $\C[x]$ is the principal specialization $s_\lambda(1,u,u^2,\ldots)$, whose lowest term is $u^{n(\lambda)}$~\cite[I]{Mac}. So $d\ge n(\lambda)$. Restriction to the subspaces embeds $\C[X_m^s]$ in a module induced from the stabilizer of one subspace, on which the permutations within each block act trivially. By Frobenius reciprocity, every constituent of $\C[X_m^s]$ has a nonzero vector fixed by the Young subgroup $\Sym_m^s$. By Young's rule $\lambda$ dominates $(m^s,1^r)$.

The Cherednik operators $\xi_N=O$ and $\xi_i=q^{-1}\mathcal T_i\xi_{i+1}\mathcal T_i$ commute. With the parameters $(q,t)$ of~\cite{Du} equal to our $(t,q)$,
\[
 \xi_ix^\alpha=q^{N-\rho_\alpha(i)-m\alpha_i}x^\alpha+\sum_{\beta\lhd\alpha}c_{\alpha\beta}\,x^\beta
\]
\cite[\S2.1, (1)]{Du}, which Dunkl cites from Baker and Forrester~\cite{BF}. Here $\beta\lhd\alpha$ when the decreasing rearrangement of $\beta$ is strictly dominated by that of $\alpha$, or the rearrangements agree and the partial sums of $\beta$ are at most those of $\alpha$, with $\beta\ne\alpha$. So the joint generalized eigenvalues of the $\xi_i$ on $\C[x]_d$ are the diagonal entries, each with the multiplicity of its exponent vector. On $W$, $\xi_N=1$ and $\xi_i=q^{i-N}\mathcal T_i\cdots\mathcal T_{N-1}\mathcal T_{N-1}\cdots\mathcal T_i$, Dunkl's Jucys--Murphy operator (written $\omega_i$ in~\cite[\S1]{Du}, not our $\omega$). On $E_\lambda$ these act diagonally, with joint eigenvalues $(q^{c(i,Y)})_i$ for the reverse standard tableaux $Y$ of shape $\lambda$, where $c(i,Y)$ is the content of the box of $Y$ holding $i$~\cite[\S2.3]{Du}, \cite[Prop.~2.1]{CD}; Murphy~\cite{Mu} and Mathas~\cite[Ch.~3]{Ma} treat the additive Jucys--Murphy elements $L_k$, and $1+(q-1)L_k$ is the multiplicative form, before the indices are reversed. Renumbering $Y$ by $k\mapsto N+1-k$ gives a standard tableau $T$ with $c(i,Y)=c_T(N+1-i)$. As $W$ is a subquotient of $\C[x]_d$ and $q$ has infinite order, the exponents agree. For a module of singular polynomials, on which the Cherednik and Jucys--Murphy operators agree, Dunkl derives this equality of weights after~\cite[Prop.~12]{Du}. Here $W$ is only a subquotient, and the weight is lifted to $\C[x]_d$ through a joint generalized eigenspace.
\end{proof}

From now on $(r,s,m)=(3,2,3)$, so $N=9$ and $t=q^{-3}$.

\begin{lemma}\label{lem:certificates}
For $(r,s,m)=(3,2,3)$, $L_q=J_q$ in every degree.
\end{lemma}
\begin{proof}
Suppose not, let $d$ be the first degree of difference, and let $E_\lambda$ occur in $W$. The program \texttt{checks/strings\_cases.py} runs through the partitions of $9$. Those satisfying the conditions of Lemma~\ref{lem:discrepancy}, with the weight condition tested on the tableau filled row by row, give the six cases $(d,\lambda)=(3,(8,1))$, $(7,(6,3))$, $(8,(5,4))$, $(10,(5,2,2))$, $(11,(4,3,2))$ and $(12,(3,3,3))$.

Suppose $d\ne10$. The program finds a standard tableau $T$ of shape $\lambda$. By Lemma~\ref{lem:discrepancy} and its proof, $W$ contains a joint eigenvector of the $\xi_i$ with exponents $c_T(N+1-i)$. Generalized eigenspaces pass to quotients, so $(J_q)_d$ contains a nonzero $f$ in the joint generalized eigenspace with these exponents. Let $x^\alpha$ be a $\lhd$-maximal monomial of $f$. By triangularity, the coefficient of $x^\alpha$ in $(\xi_i-q^{c_T(N+1-i)})^kf$ is a power of $q^{N-\rho_\alpha(i)-m\alpha_i}-q^{c_T(N+1-i)}$ times that of $f$. So $\alpha$ has the diagonal weight of $T$, and the program lists all such $\alpha$ (one, three in degree~$8$). For each it finds two disjoint increasing triples of indices with the following property. Every $\beta\ne\alpha$ of degree $d$ that agrees with $\alpha$ off the triples and has the same sum over each triple satisfies $\alpha\lhd\beta$. Restrict $f$ to the subspace of $Z_q$ on which the two triples form strings. Then $x^\beta$ restricts to a nonzero multiple of a monomial in the string parameters and the remaining variables, and the monomials colliding with that of $x^\alpha$ are these $\beta$. They do not occur in $f$, by maximality of $\alpha$. So $f$ does not vanish on $Z_q$, a contradiction. The witnesses are as follows, with the exponents $c_T(N+1-i)$, $i=1,\ldots,9$, listed in order and the triples numbered from $1$.
\begin{center}
\begin{tabular}{@{}llll@{}}
$(d,\lambda)$ & Exponents & Monomials $\alpha$ & Triples\\ \hline
$(3,(8,1))$ & $(-1,7,6,5,4,3,2,1,0)$ & $(3,0^8)$ & $(2,3,4)$, $(5,6,7)$\\
$(7,(6,3))$ & $(1,0,-1,5,4,3,2,1,0)$ & $(2,2,3,0^6)$ & $(1,2,3)$, $(4,5,6)$\\
$(8,(5,4))$ & $(2,1,0,-1,4,3,2,1,0)$ & $(0^3,3,1^5)$, $(1,2,2,3,0^5)$, $(2^4,0^5)$ & $(1,2,3)$, $(5,6,7)$\\
$(11,(4,3,2))$ & $(-1,-2,1,0,-1,3,2,1,0)$ & $(3,3,1,2,2,0^4)$ & $(3,4,5)$, $(6,7,8)$\\
$(12,(3,3,3))$ & $(0,-1,-2,1,0,-1,2,1,0)$ & $(2,3,3,1,1,2,0^3)$ & $(1,2,3)$, $(4,5,6)$
\end{tabular}
\end{center}

Suppose $d=10$, so $\lambda=(5,2,2)$. By Lemma~\ref{lem:limitideal} the dimensions of $L_q$ are those of $J_1=I_{1/3}^2$. Dunkl's singular polynomials of type $\tau_c^j$~\cite[\S6]{Du05} generate $I_c^j$, as Etingof and Stoica show in the proof of their Theorem~5.10~\cite{ES}. Their Theorem~5.10(ii) gives $\tau_c^j=(jm-1,m-1,\ldots,m-1,s_j)$, a partition of $N$, where $s_j$ is the remainder of $N-(j-1)m$ on division by $m-1$, so its parts $m-1$ sum to $N-jm+1-s_j$. At $(N,m,j)=(9,3,2)$ this gives $s_2=0$, two parts $2$ and $\tau_c^2=(5,2,2)$. Berkesch Zamaere, Griffeth and Sam give a generating Jack polynomial of this type and degree~$10$, at their $(n,s,m,\ell)=(9,2,3,1)$~\cite[Notation~3.1, Prop.~3.2]{BGS}. The identity $\sum_ix_iD_i=\deg-c\sum_{i<j}(1-s_{ij})$ confirms the degree $c(\binom N2-\mathrm{ct}(\tau))=(36-6)/3=10$. So $(J_q)_9=(L_q)_9=0$, and as in the proof of Lemma~\ref{lem:discrepancy} the multiplicity of $E_{(5,2,2)}$ in $(L_q)_{10}$ is that of $S^{(5,2,2)}$ in $(J_1)_{10}$, which is positive. At $q$ itself, Colmenarejo and Dunkl constructed singular nonsymmetric Macdonald polynomials of this type in degree~$10$~\cite[Thm.~1.1]{CD}: their $(N,n,m,d,K)=(9,3,1,2,2)$ gives the partition $(3,3,2,2,0^5)$ of their (3.1) and Definitions~3.1 and~3.4, and their $(q,t)=(u^{-3},u)$ is our $(t,q)$. The argument below concerns the multiplicity of this type in $(J_q)_{10}$. Now Lemma~\ref{lem:stable} gives $O=1$ on all of $(J_q)_{10}$. If $W$ also contained $E_{(5,2,2)}$, then the semisimple module $(J_q)_{10}$ would contain two copies. The joint eigenspace of the row-filled tableau would then have dimension at least two in $\C[x]_{10}$. But the program finds a single monomial of degree $10$ with that diagonal weight.
\end{proof}

The program also runs two controls that must fail. Breaking ties in $\rho_\alpha$ by decreasing index changes the list of cases. The search for a certificate for $(5,2,2)$ in degree $10$ finds none, as it must for every $q$ of infinite order: the program compares integer exponents of $q$, which determine the weights. By the proof above, $(L_q)_{10}$ contains $E_{(5,2,2)}$, and Lemma~\ref{lem:stable} with $(J_q)_9=0$ gives $O=1$ on $(J_q)_{10}\supseteq(L_q)_{10}$. So the standard tableau weights of shape $(5,2,2)$ occur in $L_q\subseteq J_q$, and no vanishing obstruction of the tested kind can exclude them.

With Lemma~\ref{lem:certificates} in place of Lemma~\ref{lem:flat}, the proof of Theorem~\ref{thm:strings} gives $\Hilb A=\Hilb A^{\rm rat}$ for $(r,s,m)=(3,2,3)$ at every $q$ of infinite order.
\end{appendices}

\medskip
\noindent Numbered citations follow the linked arXiv versions and the second edition of Macdonald's book.

\paragraph{Versions.} Version~1 (December 2, 2026) is archived at \href{https://doi.org/10.5281/zenodo.24744385}{doi:10.5281/zenodo.24744385}. Version~2 (December 3, 2026), at \href{https://doi.org/10.5281/zenodo.24784654}{doi:10.5281/zenodo.24784654}, added Theorem~\ref{thm:cm} with Section~\ref{sec:cm}, Propositions~\ref{prop:module} and~\ref{prop:free}, and the comparison with the rational results of Brookner, Corwin, Etingof and Sam and of Etingof, Gorsky and Losev. Version~3 adds Theorems~\ref{thm:strings} and~\ref{thm:wheelcm}, Proposition~\ref{prop:jantzen}, Section~\ref{sec:strings}, Appendices~\ref{app:strings}, \ref{app:pointwise} and~\ref{app:wheels}, and the program \texttt{checks/strings\_cases.py}. Theorem~\ref{thm:wheelcm}(iii) settles the freeness that version~2 left open on $q^2t=1$ and $qt^2=1$. The statements and proofs of Theorems~\ref{thm} and~\ref{thm:cm} are unchanged apart from wording, as are the earlier checks.

\end{document}